\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\calclayout
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}\newcommand{\cO}{\mathcal O}
\newcommand{\Darc}{\mathcal D_\rho}
\newcommand{\Sfr}{\mathfrak S}\newcommand{\Jfr}{\mathfrak J}
\newcommand{\Mfr}{\mathfrak M}\newcommand{\mfr}{\mathfrak m}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Mor}{Mor}\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}\DeclareMathOperator{\meas}{meas}
\DeclareMathOperator{\htp}{ht}
\newcommand{\boxwt}{\mathbf 1_{[-1,1]^n}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\renewcommand{\le}{\leqslant}\renewcommand{\ge}{\geqslant}
\title{Birch's theorem in fewer variables}
\author{Sam Chow}
\address{Mathematics Institute, Zeeman Building, University of Warwick, Coventry CV4 7AL, United Kingdom}
\email{Sam.Chow@warwick.ac.uk}
\author{Rainer Dietmann}
\address{Department of Computing, Security and Mathematics, Royal Holloway, University of London,
Egham TW20 0EX, United Kingdom}
\email{Rainer.Dietmann@rhul.ac.uk}
\subjclass[2020]{11P55 (primary); 11D45, 14G05, 14J45 (secondary)}
\keywords{Birch's theorem, Bombieri--Lang, circle method}
\hypersetup{pdftitle={Birch's theorem in fewer variables},pdfauthor={Sam Chow and Rainer Dietmann},pdfkeywords={Birch's theorem, Bombieri--Lang, circle method}}
\begin{document}
\begin{abstract}
Assume weak Bombieri--Lang over $\Q$. For an integral form in $n$ variables of degree $d$ whose
affine critical locus has codimension $M$, we obtain the Hardy--Littlewood
asymptotic formula with a power-saving error if $M\ge1.841^d$ and $d$ is
sufficiently large. For $G(x)+J(y)+cu^d$, where $c\ne0$ and $G,J$ are
arbitrary non-singular forms of degree $d$ in disjoint blocks of $d$ variables,
we obtain the asymptotic in $2d+1$ variables at every integral target.
For every degree-$d$ polynomial over $\Q$ whose leading form has $M\ge2d-1$,
we count $O_{n,d,\eps}(P^{n-d+\eps})$ integral points in $[-P,P]^n$ on
each affine fibre. This threshold is sharp, and the estimate is uniform in the
coefficients. It gives a second proof of Davidson and Wooley's deduction of
the $X^\eps$-form of Hypothesis~$K^*$ from weak Bombieri--Lang.
For smooth systems of $R$ forms we save $s$ powers of $P$,
up to $P^\eps$, in mean square when $n\ge C_sRd^{s+1}$. Unconditionally,
for every smooth hypersurface $X\subset\PP^{n-1}_{\C}$ of degree
$d\ge2$ with $n\ge2d$ and $(d,n)\ne(2,4)$, the space of parametrised
maps $\PP^1\to X$ of each degree is normal and irreducible of the
expected dimension.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Assuming weak Bombieri--Lang over $\Q$, we obtain Birch's asymptotic formula
with a power saving for a degree-$d$ form whose affine critical locus has
codimension at least $1.841^d$, for all sufficiently large $d$.
For two non-singular forms of degree $d$ in disjoint blocks and one additional
$d$th power, $2d+1$ variables suffice in every degree $d\ge2$. Both results
hold uniformly in the integral target, including zero. Their common input is
an upper bound for the number of integral points on a polynomial fibre.

For fixed integral polynomials $g_1,\ldots,g_r$ of degrees $d_1,\ldots,d_r$,
the tuple $(g_1,\ldots,g_r)$ takes $O_g(P^D)$ values on the integral box
$[-P,P]^n$, where $D=\sum_i d_i$. Some fibre therefore contains
$\gg_g P^{n-D}$ points. Our first theorem gives a matching upper bound up
to $P^\eps$ on \emph{every} fibre, under the following qualitative hypothesis.

\smallskip\noindent\textbf{Weak Bombieri--Lang over $\Q$.}
\emph{If $X$ is a positive-dimensional smooth projective geometrically
integral variety of general type over $\Q$, then $X(\Q)$ is contained in
a proper closed subset of $X$.}

On 7 December 2026 Alp\"oge announced joint work on Vojta's conjecture
and its consequences, including Bombieri--Lang over number fields
\cite{Alpoge}. The accompanying archive gives Lean statements of
non-density and of a uniform version, with proof placeholders. The
qualitative assertion over $\Q$ above would supply our arithmetic
hypothesis. In particular, we deduce the coefficient uniformity in
Theorem~\ref{th:affine} from qualitative non-density alone.

\begin{theorem}[Integral points on affine fibres]\label{th:affine}
Assume weak Bombieri--Lang over $\Q$. Let $g_i\in\Q[x_1,\ldots,x_n]$
have degrees $d_i\ge1$ and leading forms $f_i$, and suppose $D=\sum_{i=1}^r d_i>r$.
Write $J_f$ for the Jacobian of $(f_1,\ldots,f_r)$ and put
\[
 \sigma=\dim_{\C}\{x\in\A^n:f_1(x)=\cdots=f_r(x)=0,\ \rank J_f(x)<r\}.
\]
Suppose $n-\sigma\ge2d_1-1$ if $r=1$, or $n-\sigma\ge3D-1$ if $r\ge2$.
For $P\ge1$, $\eps>0$ and every $b\in\Q^r$ one has
\[
 \#\{x\in[-P,P]^n\cap\Z^n:g_i(x)=b_i\ (1\le i\le r)\}
 \ll_{n,d_1,\ldots,d_r,\eps}P^{n-D+\eps}.
\]
The implied constant is independent of the coefficients and of $b$.
\end{theorem}

For a single form $F$ of degree $d\ge2$, Euler's identity gives
$\sigma=\dim_\C\{x:\nabla F(x)=0\}$. In particular $\sigma=0$ when $F$ is
non-singular. The threshold $2d-1$ for one equation is sharp. In $2d-2$ variables the
non-singular form $\sum_{i=1}^{d-1}(x_i^d-y_i^d)$ vanishes on the
$(d-1)$-dimensional subspace $x=y$, whereas $n-d=d-2$.

The geometric input is unconditional. Put $S_e=\C[U,V]_e$.
For a hypersurface 
\[
X=\{F=0\}\subset\PP^{n-1}_{\C}
\]
let $W_e(F)$ be the
affine scheme in $S_e^n$ cut out by the $de+1$ coefficients of
\[
F(x_1(U,V),\ldots,x_n(U,V)).
\]
We call a tuple \emph{primitive} if its coordinates have no common zero
in $\PP^1$. The primitive locus in $\PP(W_e(F))$ is $\Mor_e(\PP^1,X)$,
the scheme of parametrised maps of hyperplane degree $e$.

\begin{theorem}[Spaces of maps]\label{th:maps}
Let $F\in\C[x_1,\ldots,x_n]$ be a form of degree $d\ge2$, let
$X=\{F=0\}\subset\PP^{n-1}_{\C}$, and put
$\sigma=\dim_\C\{x\in\A^n:\nabla F(x)=0\}$. Let $e\ge0$.
If $n-\sigma\ge2d-1$, then $W_e(F)$ is a complete intersection of
dimension $(n-d)e+n-1$.

If $X$ is smooth, $n\ge2d$ and $(d,n)\ne(2,4)$, then $W_e(F)$ is
normal and integral, and $\Mor_e(\PP^1,X)$ is normal and irreducible
of dimension $(n-d)e+n-2$.
\end{theorem}

The degeneration in Section~\ref{sec:mixed} replaces a tuple of binary
forms by a chain of lines. Lemma~\ref{lem:endpoint} uses Yu's estimate
\cite{Yu} to bound each family of pairs of endpoints. The resulting
dimension bounds telescope along the chain. For $n\ge2d+1$,
Proposition~\ref{prop:normal} gives normality by bounding the dimension
of the singular locus of the chain. At $n=2d$ and $d\ge3$ we obtain
normality by considering chains contained in proper subvarieties of $X$
(Proposition~\ref{prop:normal2d}). The split quadric surface shows why
the exception is necessary.

For comparison, let $X$ be smooth, $d\ge3$ and $e\ge1$. For a smooth
cubic fourfold the irreducibility of $\Mor_e(\PP^1,X)$ already follows
from Coskun and Starr \cite[Theorem~1.1]{CS}. Browning and Vishe
\cite[Theorem~1.1]{BV} proved that the moduli space
$\mathcal M_{0,0}(X,e)$ of smooth-source maps up to reparametrisation is
irreducible of the expected dimension for $n>(5d-4)2^{d-1}$. Browning
and Sawin \cite[Theorems~1.1 and~1.2]{BS} obtained an irreducible locally
complete intersection for $n>(2d-1)2^{d-1}$ and, for $n>3(d-1)2^{d-1}$,
a lower bound for the codimension of its singular locus that grows
linearly with $e$. Glas and Hase-Liu \cite[Theorem~1]{GH} obtained
terminal singularities for the stack of smooth-source maps under bounds
on $n$ exponential in $d$. For $e\ge2$, Beheshti and Riedl
\cite[Theorem~1.5]{BR} proved irreducibility and the expected dimension
for the compactified Kontsevich space $\overline{\mathcal M}_{0,0}(X,e)$,
which allows reducible domains, when $d(e+1)\le n-1+e$.
Theorem~\ref{th:maps} concerns the fixed parametrised source $\PP^1$ and
the affine coefficient scheme, in a range linear in $d$ for every $e$.

\subsection{Birch's theorem}
Let $F$ be an integral form of degree $d\ge2$ in $n$ variables, and put
$e(t)=\exp(2\pi it)$ and $\T=\R/\Z$. For a compactly supported weight $w$,
a real number $P\ge2$ and $b\in\Z$, write
\[
 S_w(\alpha)=\sum_{x\in\Z^n}w(x/P)e(\alpha F(x)),\qquad
 N_w(P;b)=\sum_{\substack{x\in\Z^n\\ F(x)=b}}w(x/P).
\]
When $w$ is smooth, $N_w(P;b)$ is a smoothly weighted count of solutions to
\[
F(x) = b.
\]
We seek an asymptotic formula
\begin{equation}\label{eq:HL}
 N_w(P;b)=P^{n-d}\Sfr_F(b)\Jfr_{F,w}(b/P^d)+O_{F,w}(P^{n-d-\eta}),
\end{equation}
where $\eta>0$. The densities are defined in Section~\ref{sec:major}.
The implied constant in Theorem~\ref{th:affine} is independent of both
the coefficients and the target, whereas in \eqref{eq:HL} we seek
uniformity in $b$ for fixed $F$ and $w$.

\begin{theorem}\label{th:asym}
Assume weak Bombieri--Lang over $\Q$. Let 
\[
M=n-\dim_{\C}\{x\in\A^n:\nabla F(x)=0\}.
\]
Suppose there are integers $s\ge1$ and $0\le j\le d-2$ such that, on putting
\[
 r=\binom{d+s-1}{s},\qquad D=\binom{d+s}{s+1},
\]
one has
\begin{align}
 2M-2(r-1)&\ge 3D-1,\label{eq:rankcond}\\
 \frac{(2^{j+2}-2)s}{M}&<j+2+\frac{s}{2}-d.\label{eq:valuecond}
\end{align}
Then \eqref{eq:HL} holds uniformly in $b\in\Z$ for
$w\in C_c^\infty((-1,1)^n)$ and for $w=\boxwt$.
In particular $M\ge1.841^d$ suffices for all sufficiently large $d$.
\end{theorem}

Birch \cite[Theorem~1]{Birch} counts integral points in a dilated box with a
sharp cut-off. For a single form his condition is $M>(d-1)2^d$.
We first prove \eqref{eq:HL} for smooth weights. In Section~\ref{sec:box}
we prove absolute convergence of the singular integral for the sharp box
and deduce the unweighted count in $[-P,P]^n$ with a power-saving error
uniform in $b$, including targets with vanishing local density.
For the box at $b=0$ the main term is
positive if non-singular zeros exist over $\R$ and every $\Q_p$. The implied constant in the error term is ineffective owing to the use of weak Bombieri--Lang in Lemma \ref{lem:mark}.

Diao and Wurzinger
\cite[Theorem~1.1 and (1.1)]{Diao} obtain the smooth Hasse principle
unconditionally for $M\ge2^{d+1}-3$, with a weighted asymptotic at
target zero for smooth weights supported away from the critical locus. Our conditional result lowers the exponential base.
A polynomial bound for the general asymptotic over $\Q$ remains open.
Over rational function fields Hase-Liu \cite{Hase} obtains a quadratic
range for sufficiently large constant fields of characteristic greater than $d$.

Write $\|\cdot\|$ for distance to the nearest integer and, for $0<\rho<1/8$, put
\begin{equation*}
 \Darc=\{\alpha\in\T:q+P^d\|q\alpha\|>P^{1-\rho}\text{ for every integer }q\ge1\}.
\end{equation*}

For a class of non-diagonal forms, we reach the $2d+1$-variable threshold
familiar from Waring's problem.
\begin{theorem}\label{th:blocks}
Assume weak Bombieri--Lang over $\Q$. Let $G$ and $J$ be non-singular integral
forms of degree $d\ge2$ in disjoint blocks of $m$ and $l$ variables respectively,
let $c\in\Z\setminus\{0\}$, and put
\[F(x,y,u)=G(x)+J(y)+cu^d.\]
If $m\ge d$ and $l\ge d$, then \eqref{eq:HL} holds with a power-saving error,
uniformly in $b\in\Z$, for $w\in C_c^\infty((-1,1)^n)$ and for $w=\boxwt$,
where $n=m+l+1$. In particular, $2d+1$ variables suffice.
\end{theorem}
\begin{proof}
First take $w$ smooth. Enclose its support in a product box and Fourier
invert $w$ at cost $\|\widehat w\|_1\ll\|w\|_{C^{n+1}}$. The resulting
sum factors into block sums $U,V,W$ with arbitrary real linear twists.
Orthogonality bounds $\int_\T |U|^2$ by the number of pairs with
$G(x)=G(x')$. The difference form is non-singular in $2m$ variables, so
Theorem~\ref{th:affine} gives
\[
 \int_\T |U|^2\dd\alpha\ll P^{2m-d+\eps},\qquad
 \int_\T |V|^2\dd\alpha\ll P^{2l-d+\eps}.
\]
For $\alpha\in\Darc$, Dirichlet approximation gives a reduced fraction
$a/q$ with $q\le\lceil P^{d-1/2}\rceil$ and $|qc\alpha-a|\le P^{1/2-d}$.
Here $q>P^{1/2}$ for large $P$, since otherwise $|c|q$ would violate the
defining inequality for $\Darc$. Weyl's inequality \cite[Chapter~2]{Vaughan}
gives $W\ll P^{1-\delta}$ for some $\delta>0$, uniformly in the twist.
Thus Cauchy--Schwarz gives
\[
 \int_{\Darc}|UVW|\dd\alpha\ll P^{m+l+1-d-\delta+\eps}.
\]
Take $\eps<\delta$. The sum of the three forms is non-singular and $n>2d$,
so Lemma~\ref{lem:major} supplies the main term. Section~\ref{sec:box}
gives the sharp box.
\end{proof}

Davidson and Wooley \cite{DW} deduced the diagonal $2d+1$-variable
asymptotic from Hypothesis~$K^*$ under weak Bombieri--Lang.
Birch, Davenport and Lewis \cite{BDL} obtained an asymptotic lower bound
for equations $aN(x)+bN(y)=cu^d$ in $2d+1$ variables under local
solubility conditions. For $d\ge3$ a degree-$d$ field norm splits over
$\C$ into $d$ linear factors and is singular. Theorem~\ref{th:blocks}
allows arbitrary non-singular blocks. Corollary~\ref{cor:threeblocks}
treats three summands with shared variables.

\subsection{Equal values and Hypothesis \texorpdfstring{$K^*$}{K*}}
Let $g\in\Q[x_1,\ldots,x_m]$ have degree $d\ge2$ and leading form $G$.
Put $\sigma_G=\dim_\C\{x:\nabla G(x)=0\}$. The leading form of the
difference $g(x)-g(x')$ has critical locus of codimension $2(m-\sigma_G)$.
Hence under weak Bombieri--Lang, if $m-\sigma_G\ge d$, Theorem~\ref{th:affine} gives
\begin{equation}\label{eq:equal}
 \#\{x,x'\in[-P,P]^m\cap\Z^m:g(x)=g(x')\}\ll_{m,d,\eps}P^{2m-d+\eps}.
\end{equation}
In particular, if $g(x)=\Phi(x,z)$ for a degree-$d$ form with
$\Phi(x,0)=G(x)$, the same estimate holds uniformly in the fixed
integral parameter $z$. This is the form used in Corollary~\ref{cor:threeblocks}.

\begin{corollary}[Hypothesis $K^*$]\label{th:K}
Assume weak Bombieri--Lang over $\Q$. For every integer $k\ge2$ and every
$\eps>0$ one has
\[\#\Big\{(x,y)\in\{1,\ldots,\lfloor P\rfloor\}^{2k}:
 \sum_{i=1}^k x_i^k=\sum_{i=1}^k y_i^k\Big\}\ll_{k,\eps}P^{k+\eps}.\]
Equivalently, if
\[
 r_k(m)=\#\{x\in\Z_{>0}^{k}:x_1^k+\cdots+x_k^k=m\},
\]
then $\sum_{m\le X}r_k(m)^2\ll_{k,\eps}X^{1+\eps}$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:equal} with $g(x)=\sum_{i=1}^k x_i^k$ in $m=k$ variables,
and restrict to positive coordinates. Every representation of an integer
at most $X$ uses variables at most $X^{1/k}$, so the first estimate
implies the second on taking $P=X^{1/k}$ and adjusting $\eps$.
Conversely every tuple counted in the box has common sum at most
$kP^k$, so the second estimate with $X=kP^k$ implies the first.
\end{proof}
Hardy and Littlewood's Hypothesis~$K$ \cite{HLK} asserted the pointwise bound
\[
r_k(m)\ll_{k,\eps}m^\eps.
\]
In 1936 Mahler \cite{MahlerK} disproved it for
cubes by showing that $r_3(t^{12})\gg t$. In 1973 Erd\H{o}s and
Szemer\'edi \cite[p.~84, (5)]{ESK} proposed the mean-square bound in
Corollary~\ref{th:K} and observed that it suffices for the same applications
to Waring's problem. We use Hooley's \cite{HooleyK} notation $K^*$ for this
$X^{1+\eps}$ bound.

For cubes, Hooley \cite{HooleyK} and Heath-Brown \cite{HBK} obtained the
$X^{1+\eps}$ bound under hypotheses on Hasse--Weil $L$-functions.
The name Hypothesis~$K^*$ is also used for the sharper bound
$\sum_{m\le X}r_k(m)^2\ll_k X$ when $k\ge3$ (see Pierce
\cite[Conjecture~2]{PierceK}). Wang \cite[Theorem~1.7]{WangK} obtained this
sharper bound for cubes under additional hypotheses, including a ratios
conjecture. In all degrees, Davidson and Wooley \cite{DW} deduced the
$X^{1+\eps}$ bound from weak Bombieri--Lang by polynomial substitution into
auxiliary varieties of general type. Corollary~\ref{th:K} recovers their
bound by applying the coefficient-uniform count to a single difference form.

Under weak Bombieri--Lang, Davidson and Wooley
\cite[Theorem~1.3]{DWsystems} obtain the bound $O(P^{D+\eps})$, uniformly
in the targets, for diagonal systems in $2D$ variables with pairwise
distinct degrees of sum $D$ and a common vector of non-zero rational
coefficients. For $r\ge2$, Theorem~\ref{th:affine} treats general polynomial
systems with $n-\sigma\ge3D-1$. Its bound is uniform in both the targets
and the coefficients.

\subsection{Proof outline}
For a general form we count pairs of points at which a system of polars
takes the same values. For a sum of forms in disjoint blocks we count
equal values of one form on each block.

Combining the respective dimension bounds with
Theorem~\ref{th:count} gives the two counting estimates
\[
\begin{aligned}
 \text{Lemma~\ref{lem:dim}}+\text{Theorem~\ref{th:count}}
 &\Longrightarrow \text{Theorem~\ref{th:mixed}},\\
 \text{Theorem~\ref{th:maps} (dimension)}+\text{Theorem~\ref{th:count}}
 &\Longrightarrow \text{Theorem~\ref{th:affine} for }r=1.
\end{aligned}
\]
The main applications of these estimates are
\[
\begin{aligned}
 \text{Theorem~\ref{th:mixed}}&\longrightarrow
 \text{Corollary~\ref{cor:shared}}\longrightarrow
 \text{Proposition~\ref{prop:second}}\longrightarrow
 \text{Theorem~\ref{th:asym}},\\
 \text{Theorem~\ref{th:affine}}&\longrightarrow
 \eqref{eq:equal}\longrightarrow
 \text{Theorem~\ref{th:blocks} and Corollary~\ref{th:K}}.
\end{aligned}
\]

Only the dimension assertion of Theorem~\ref{th:maps} enters the second
count. Neither count requires normality or irreducibility of the spaces
of maps.

Theorem~\ref{th:count} bounds the number of rational points of bounded
height in terms of the Fujita invariants of subvarieties.
In Appendix~\ref{app:fibres} the uniformity lemmas of
Davidson and Wooley \cite{DW} turn weak Bombieri--Lang into a uniform
slicing estimate. Lemma~\ref{lem:join} supplies the required sections of
general type on products of affine cones, and Lemma~\ref{lem:productpoly}
controls the tuples on the exceptional hypersurface. To apply the resulting
count to a mixed-degree system, we bound the dimensions of families of
rational curves by degenerating them to chains of lines
(Lemma~\ref{lem:dim}). These dimension bounds control the Fujita
invariants and give the homogeneous count $O(P^{n-D+\eps})$ of
Theorem~\ref{th:mixed} when $n-\sigma\ge 3D-1$.
Corollary~\ref{cor:shared} applies it to a difference system.

In our work on Waring's problem \cite{CD} we controlled large values of a
Weyl sum on fibres of multiplication on the circle, after factoring the
summation variables. Here a common factor in all $n$ coordinates would
leave too few points. Instead, for an integral
$n\times s$ matrix $V$ we write
\[
 F(x+Vt)=F(Vt)+\sum_{|\nu|<d}C_\nu(x)t^\nu .
\]
We group $x$ by the values of $C_\nu(x)$ for $0<|\nu|<d$. On squaring
and integrating over the circle, orthogonality imposes the remaining
equation $C_0(x)=C_0(x')$, since $C_0=F$. Thus the count in
\eqref{eq:A} concerns the homogeneous equations
$C_\nu(x)-C_\nu(x')=0$ for $|\nu|<d$. Lemma~\ref{lem:polar} lets us
choose $V$ so that \eqref{eq:rankcond} suffices for
Corollary~\ref{cor:shared}. Since the target of this difference system is zero,
the homogeneous count suffices and the proof of Theorem~\ref{th:asym}
is independent of Theorem~\ref{th:affine}. For a fixed smooth
weight $w$, averaging over the coefficients of the linear terms in $t$
then gives the minor-arc estimate of Proposition~\ref{prop:second}, namely
\begin{equation}\label{eq:minor2}
 \int_{\Darc}|S_w(\alpha)|^2\dd\alpha\ll P^{2n-d-s(1-\rho)+\eps}.
\end{equation}

To pass to a first moment, we use \eqref{eq:minor2} for large values of
$|S_w|$. For smaller values we integrate the distribution bound in
Lemma~\ref{lem:exception}, retaining the denominator sizes in Diao and
Wurzinger's differencing argument \cite{Diao}. Condition~\eqref{eq:valuecond}
allows a choice of threshold for which both contributions are
$O(P^{n-d-\eta})$ for some $\eta>0$. Proposition~\ref{prop:singmajor}
supplies the major-arc formula for smooth weights. Optimising $s$ and $j$
in Section~\ref{sec:base} gives the bound $M\ge 1.841^d$ for large $d$.
In Section~\ref{sec:box} we use the decay of the oscillatory integral
over the box to prove that the real density is H\"older continuous.
Homogeneity then allows us to pass to the sharp box uniformly in the target.

For a single equation the endpoint estimate of Lemma~\ref{lem:endpoint}
sharpens the chain argument to give the dimension assertion of
Theorem~\ref{th:maps} at $n-\sigma\ge 2d-1$. For a smooth hypersurface
with $n\ge2d+1$, Proposition~\ref{prop:normal} bounds the dimension of
the singular locus of the chain to prove normality and irreducibility.
When $n=2d$ and $d\ge3$, the chain itself can be singular in codimension
one. In Proposition~\ref{prop:normal2d} we use the fact that a family of
primitive tuples in the singular locus of $W_e(F)$ sweeps out a proper
subvariety of $X$. Degenerating within this subvariety gives the
codimension-two bound needed for normality. These geometric results
are unconditional. The dimension bound already
suffices for the sharp homogeneous count under weak Bombieri--Lang.
For arbitrary affine fibres, Section~\ref{sec:affineproof} homogenises
several copies of the fibre with a common extra variable and applies
Theorem~\ref{th:count}. Taking roots gives Theorem~\ref{th:affine}
uniformly in the coefficients and the target. For Theorem~\ref{th:blocks}
we use \eqref{eq:equal} on each of the two blocks and Weyl's inequality
on the remaining $d$th power. Lemma~\ref{lem:major} supplies the main
term. Taking $g(x)=x_1^k+\cdots+x_k^k$ in \eqref{eq:equal} gives
Corollary~\ref{th:K} directly. Both applications use only homogeneous
difference forms. In Corollary~\ref{cor:threeblocks}, fixing the shared
variables changes the lower-degree coefficients, so the uniformity of
\eqref{eq:equal} comes into play.

For systems, Theorems~\ref{th:weakmean} and~\ref{th:mean} adapt the
translated second moment to one and to $s$ directions respectively.
Bessel's inequality then gives a mean square over the targets. For
several equations the major-arc estimates come from Lemma~\ref{lem:systemmajor}
and its proof. For coupled blocks, Theorem~\ref{th:interaction} combines
the minor-arc estimate for one block with an equal-values estimate for
the other. Corollary~\ref{cor:product} uses the operator norm of a matrix
of phases for a single product term, whereas Theorem~\ref{th:many}
averages over the coefficients of several product terms. Both use
Corollary~\ref{cor:shared}. Proposition~\ref{prop:sparse} explains why restricting to a sparser
set of shifts has limited scope. For a generic form it gives a lower bound
on the number of terms required to represent the translates exactly.

\subsection{Polynomial ranges}
For systems of $R$ forms of degree $d$ defining a smooth complete
intersection, Theorem~\ref{th:mean} gives, under weak Bombieri--Lang,
a smooth asymptotic with error at most $P^{n-Rd-\delta}$ for all but
$O_{\eps,\delta}(P^{Rd-s+2\delta+\eps})$ targets in a box of radius $P^d$
when $n\ge C_sRd^{s+1}$. Here $s$ is fixed, as are the forms and the
weight. For $s=1$, quadratically many variables in $d$ suffice. The
exceptional set may contain zero. For prescribed targets,
Theorem~\ref{th:blocks} gives a linear range for two disjoint blocks and
one extra power. When $A(x)B(y)$ replaces $cu^d$,
Corollary~\ref{cor:product} gives a linear range under smoothness
conditions. Section~\ref{sec:products} treats several products. If $G$ and $J$
are non-singular integral forms of degree $d$ in disjoint blocks of $m$ and $l$
variables, respectively, then under weak Bombieri--Lang
Theorem~\ref{th:interaction} gives \eqref{eq:HL} for $G(x)+J(y)$ provided
\begin{equation}\label{eq:twoblocks}
 2m\ge\tfrac32d(d+1)+2(d-1)-1,\qquad l\ge d .
\end{equation}
Section~\ref{sec:sparse} explains why merely selecting a sparse set of
shifts still leaves exponentially many coefficients for a generic form.

\subsection{The counting input}
For a geometrically integral $X\subset\PP^{n-1}_{\Q}$ let $H$ be its
hyperplane class and $\htp$ the maximum norm of primitive integral
coordinates. For an integral $Y\subseteq X_{\overline\Q}$ of positive
dimension put
\[a(Y,H)=\inf\{t\in\R:K_{\widetilde Y}+tH\text{ is pseudo-effective}\},\]
where $\widetilde Y$ is a smooth projective resolution and pullbacks are
understood. Pseudo-effectivity means membership in the closure of the cone
of effective numerical divisor classes. For an open set $U\subset X$
defined over $\Q$ let $N_U(P)$ count its rational points of height at most $P$.
\begin{theorem}\label{th:count}
Assume weak Bombieri--Lang. If $a\ge1$ and $a(Y,H)\le a$ for every such $Y$
meeting $U_{\overline\Q}$, including $X_{\overline\Q}$ itself when
applicable, then
\[N_U(P)\ll_{n,\deg X,\eps}P^{a+\eps}.\]
The estimate also holds for non-zero integral vectors of maximum norm at
most $P$ that project to $U$.
\end{theorem}
The proof is given in Appendices~\ref{app:fibres} and~\ref{app:cones}.

\subsection{Open problems}\label{sec:questions}

\smallskip\noindent\emph{Two blocks in $2d+1$ variables.}
Let $G$ and $J$ be non-singular integral forms of degree $d\ge2$ in disjoint
blocks of $d+1$ and $d$ variables respectively. Does \eqref{eq:HL} hold
for $G(x)+J(y)$, with a power-saving error uniform in $b\in\Z$?
Under weak Bombieri--Lang, Theorem~\ref{th:blocks} gives this when
$G(x)=G_0(x_1,\ldots,x_d)+cx_{d+1}^d$ with $c\ne0$. For general $G$,
even under this hypothesis, Cauchy--Schwarz and \eqref{eq:equal} give only
$O(P^{d+1+\eps})$ for the minor-arc integral. The main term has scale $P^{d+1}$.

\smallskip\noindent\emph{A quadratic bound at target zero.}
Is there an absolute constant $C$ such that \eqref{eq:HL} holds at $b=0$
for every non-singular integral form of degree $d$ in $n\ge Cd^2$ variables?
Under weak Bombieri--Lang, Theorem~\ref{th:weakmean} reaches this range for
smooth weights and almost all targets. Over
rational function fields, Hase-Liu \cite{Hase} obtains a quadratic bound
for smooth hypersurfaces when the characteristic exceeds $d$ and the
constant field is sufficiently large.

\smallskip\noindent\emph{Irrational shifts.}
For a real polynomial $K$ of degree $d$ in $n$ variables with leading form
$K_d$, consider the asymptotic formula
\begin{equation}\label{eq:inequalityquestion}
 \#\{z\in[-P,P]^n\cap\Z^n:|K(z)-\tau|<\eta\}
 =2\eta\,\Jfr_{K_d,\Box}(0)P^{n-d}+o(P^{n-d})
\end{equation}
for fixed $\tau\in\R$ and $\eta>0$, where $\Box$ denotes the weight
$\boxwt$. Put $\mathbf v=(1,\ldots,1)$, let $F$ be an integral form
with $\mathbf v\cdot\nabla F\not\equiv0$, and let $\mu\in\R\setminus\Q$.
Does \eqref{eq:inequalityquestion} hold for $K(z)=F(z+\mu\mathbf v)$
under the hypotheses on $M$ in Theorem~\ref{th:asym}?
Chow \cite[Theorem~1.1]{ChowShifts} proves this unconditionally for
$M>(d-1)2^d$. The leading form is $F$ and the shift contributes the
irrational term $\mu\,\mathbf v\cdot\nabla F$ in degree $d-1$.

\smallskip\noindent\emph{An irrational coefficient.}
Let $G$ and $J$ now be non-singular integral forms of degree $d$ in $d$
variables each, and let $\lambda\in\R\setminus\Q$. Does
\eqref{eq:inequalityquestion} hold in $2d+1$ variables for
$K(x,y,u)=G(x)+J(y)+\lambda u^d$?
Here the leading form is irrational in the sense that it is not a real
multiple of a form with rational coefficients. For one polynomial with
such a leading form, Rydin Myerson \cite[Theorem~1.8]{RMThesis}
obtains the asymptotic unconditionally when $n\ge d2^d+1$, assuming
non-singularity for $d=2,3$ and a general-position hypothesis for
$d\ge4$. The indefinite quadratic case in five variables follows from
Eskin, Margulis and Mozes \cite{EMM}. The first case to consider is
therefore that of two ternary cubic forms and one irrational cube in
seven variables.

Under weak Bombieri--Lang, Theorem~\ref{th:blocks} gives \eqref{eq:inequalityquestion}
in $2d+2$ variables with one further term $cv^d$. Take $c\in\Z\setminus\{0\}$ and put
\[
 H(x,y,v)=G(x)+J(y)+cv^d,\qquad K(x,y,u,v)=H(x,y,v)+\lambda u^d .
\]
For each $|u|\le P$, apply the theorem to $H(x,y,v)=b$ for the $O_\eta(1)$ integers
$b$ satisfying $|b+\lambda u^d-\tau|<\eta$. The error is uniform in $b$,
so the total error is $O(P^{d+2-\delta})$ for some $\delta>0$.
Truncate the singular series by
Lemma~\ref{lem:major}. For each fixed modulus $q$, Weyl equidistribution
of $\lambda u^d/q$ modulo one gives a mean of $2\eta/q$ admissible
integers $b$ in each residue class modulo $q$, also when $u/P$ is
restricted to a fixed subinterval of $[-1,1]$ of positive length.
Since $b/P^d=-\lambda(u/P)^d+O_{\tau,\eta}(P^{-d})$ and $\Jfr_{H,\Box}$ is
continuous, the non-trivial characters also have mean zero after weighting by
$\Jfr_{H,\Box}(b/P^d)$. The trivial character gives the factor $2\eta$ and the real density
\[
 \int_{-1}^1\Jfr_{H,\Box}(-\lambda t^d)\dd t=\Jfr_{K,\Box}(0).
\]
Letting the truncation tend to infinity gives \eqref{eq:inequalityquestion}.

\subsection*{Funding}
SC is supported by a grant of use from OpenAI as part of the
`ChatGPT for Academic Researchers' programme.

\subsection*{Acknowledgements}
We thank Efthymios Sofos for discussing the singular integral.

\subsection*{AI statement}
We prompted GPT-6.2 Astra to solve, write, and revise this. We used GPT-6.3 Astra to make another revision. We human-wrote a few sentences.

\subsection*{Rights}
For the purpose of open access, the authors have applied a Creative Commons
Attribution (CC-BY) licence to any Author Accepted Manuscript version arising
from this submission.

\section{Mixed degrees and counts of equal values}\label{sec:mixed}
Let $f=(f_1,\ldots,f_r)$ be integral forms in $n$ variables of degrees
$d_i\ge1$. Write $D=\sum_i d_i$ and $B=D-r>0$. All dimensions in this
section are geometric. With $J_f$ denoting the Jacobian, put
\[
 V^*(f)=\{x\in\A^n:\rank J_f(x)<r\},\qquad
 \sigma(f)=\dim(V^*(f)\cap\{f=0\}).
\]
Thus $\sigma$ counts the vertex even for a smooth projective complete intersection.
\begin{theorem}\label{th:mixed}
Assume weak Bombieri--Lang over $\Q$. If $n-\sigma(f)\ge3D-1$, then for $P\ge1$ we have
\[
 \#\{x\in\Z^n:\|x\|_\infty\le P,\ f(x)=0\}
 \ll_{n,d_1,\ldots,d_r,\eps}P^{n-D+\eps}.
\]
\end{theorem}
For the degeneration below compare the weights on the Jacobian equations in
\cite[Proposition~10]{Hase}. We retain all coefficient equations, with
consecutive coefficient vectors as endpoints of the limiting lines.
Put $S_j=\C[U,V]_j$ and let $W_e(f)$ be the affine scheme in $S_e^n$
cut out by all coefficients of $f(x(U,V))$.
\begin{lemma}\label{lem:dim}
Under the numerical hypothesis of Theorem~\ref{th:mixed}, for every integer $e\ge0$ one has, unconditionally,
\[
 \dim W_e(f)=D_e:=(n-D)e+n-r.
\]
\end{lemma}
\begin{proof}
First suppose that $f$ cuts out a smooth projective complete intersection of codimension $r$. Put $a=n-D$ and
\[
 L=\{(v,w)\in\A^n\times\A^n:f_i(v+tw)\equiv0\text{ for all }i\}.
\]
We allow dependent and zero vectors. Let $T\subset L$ be integral and closed, let $E=\dim T$, and let
$A,C$ be the dimensions of the closures of its two projections. We claim that
\begin{equation}\label{eq:pair}2E\le2a+A+C.\end{equation}
For $E\le2a$ this follows from $E\le A+C$. Otherwise we bound both $E-A$ and $E-C$ by $a$.

Let $\mathcal R$ be the locus in $L$ where the $D$ vectors
\[
 [t^k]\nabla f_i(v+tw),\qquad 1\le i\le r,\quad 0\le k<d_i,
\]
are linearly dependent. We have $\dim\mathcal R\le n+D-1$. Indeed, fix projective coefficients
$[\lambda_{ik}]\in\PP^{D-1}$ of a dependence, and let $g$ be the largest $d_i$ involved. If $g=1$ the
constant gradients are independent by smoothness. Otherwise, retain $f(v)=0$ and the degree-$(g-1)$
parts of the components of the dependence, including zero parts. On the subspace $w=cv$ these latter
equations become
\[
 \sum_{i:d_i=g}\left(\sum_{k=0}^{g-1}\lambda_{ik}\binom{g-1}{k}c^k\right)\nabla f_i(v)=0.
\]
Choose $c$ so that the coefficients in parentheses are not all zero. Smoothness leaves only the origin
on this subspace. The common zero cone of the retained equations has dimension at most $n$ by the
dimension theorem. Intersecting the projective closure of the original locus at fixed $[\lambda]$ with
the hyperplane at infinity gives the same upper bound for its dimension. Varying $[\lambda]$ proves
the claim.

For fixed $v$ the displayed vectors are the gradients in $w$ of the positive-order coefficients of the
$f_i(v+tw)$. Outside $\mathcal R$ the fibre over $v$ therefore has local dimension $a$. Swapping
endpoints reverses the gradient coefficients for each $i$, so the same holds over $w$. Since
$n+D-1\le2a<E$, the generic point of $T$ lies outside $\mathcal R$. The fibre dimension theorem gives
\eqref{eq:pair}.

Write $x(t)=\sum_{j=0}^e x_jt^j$ on the chart $U=1$. For $e\ge1$ we bound $\dim W_e$ by the dimension of the chain
\[
 C_e=\{(y_0,\ldots,y_e):(y_{j-1},y_j)\in L\ (1\le j\le e)\}.
\]
Put $w_j=j(j-1)/2$, take $M>\max_jw_j$, and substitute $x_j=\lambda^{w_j-M}y_j$. In the coefficient of
$t^k$ for $f_i$, the minimum of $\sum_{p=1}^{d_i}w_{j_p}$ subject to $\sum_pj_p=k$ is attained exactly
when all indices differ by at most one. Indeed transferring a unit from the larger to the smaller of
two indices differing by at least two decreases the sum. Write $k=(j-1)d_i+h$ with $0\le h\le d_i$.
Cancel $\lambda^{(d_i-h)w_{j-1}+hw_j-Md_i}$ and set $\lambda=0$. This gives
\[
 [t^h]f_i(y_{j-1}+ty_j)=0.
\]
At shared endpoints either representation gives the same equation. For each component $T'$ of $W_e$,
the closure of the family $((\lambda^{M-w_j}x_j)_j,\lambda)$ with $x\in T'$ and $\lambda\ne0$ has
dimension $\dim T'+1$ and contains $(0,0)$. Its zero fibre has dimension at least $\dim T'$ by the
principal ideal theorem and lies in $C_e$.

For each component of $C_e$, denote its projection dimensions at the vertices and edges by $A_j,E_j$,
respectively. Adjoining successive coordinates of its generic point bounds its dimension by
\[
 A_0+\sum_{j=1}^e(E_j-A_{j-1})
 \le ae+\tfrac12(A_0+A_e)\le ae+n-r.
\]
Here we used \eqref{eq:pair} and $f(y_j)=0$. The number of coefficient equations gives the reverse
inequality, including $e=0$.

For general $f$, put $\sigma=\sigma(f)$. A general section by a linear subspace of codimension
$\sigma$ avoids the projective rank-drop locus on the zero set and is smooth of the expected dimension
by Bertini. Off that locus the Jacobian has full rank, and the section is nonempty by the dimension
theorem. Restricting all $e+1$ coefficient vectors to this subspace costs at most $\sigma(e+1)$
dimensions on each component, since every component is a cone containing zero. The smooth case now
gives the claimed upper bound, and the number of equations gives equality.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:mixed}]
The projective zero set $X$ is geometrically integral of codimension $r$ with its reduced structure.
The smooth section just constructed is a positive-dimensional complete intersection, hence connected
and integral. Each component of $X$ meets that section in at least its expected dimension, and
distinct components meet only on the rank-drop locus. Thus there is one component, of the expected
dimension.

Put $H=\cO_X(1)$ and $a=n-D$. Suppose $A:=a(Y,H)>a$ for some integral
$Y\subseteq X_\C$ of dimension $m>0$. On a smooth projective resolution
$\pi:\widetilde Y\to Y$ put $L=\pi^*H$. Since $K_{\widetilde Y}$ is not
pseudo-effective, $\widetilde Y$ is uniruled by \cite{BDPP}. As $L$ is
big and nef, \cite[Proposition~6.3]{JLR} gives almost $0$-free maps
$u:C\to\widetilde Y$ from a fixed smooth projective curve of genus $g$,
of unbounded $L$-degree $E$, with $(K_{\widetilde Y}+AL)\cdot u_*[C]=0$.

By \cite[Definitions~2.1 and~2.2]{JLR}, $u$ maps into a fibre of a smooth
morphism $U\to S$ on an open subset of $\widetilde Y$, with $u^*T_{U/S}$
of minimum slope at least $2g$. For $p\in C$, Serre duality gives
$H^1(C,(u^*T_{U/S})(-p))=0$. This is the obstruction space for deforming
$u$ in the fibres with prescribed value at $p$. Thus evaluation at $p$ on
$\Mor_S(C\times S,U)$ is smooth at $u$, so some component $\mathcal M$ of
$\Mor(C,\widetilde Y)$ through $u$ parametrises a dominant family.
By \cite[Theorem~1.9]{Debarre} and Riemann--Roch,
$\dim\mathcal M\ge\chi(C,u^*T_{\widetilde Y})=AE+(1-g)m$.

For large $E$ this exceeds $m$. Hence \cite[Theorem~3.1]{JLR} gives a
dominant family $\mathcal N$ of maps $\PP^1\to\widetilde Y$ with
$\dim\mathcal N\ge\dim\mathcal M$. Its $L$-degree $e$ is at most $E$ by
nefness, since $u_*[C]$ minus the new curve class is algebraically
equivalent to an effective cycle. On the nonempty open of maps meeting
the isomorphism locus of $\pi$, composition with $\pi$ is injective on
closed points by separatedness. The image in $\Mor_e(\PP^1,X)$ therefore
has dimension $\dim\mathcal N$. As $\Mor_e(\PP^1,X)$ is open in
$\PP(W_e(f))$, Lemma~\ref{lem:dim} gives
\[
 AE+(1-g)m\le\dim\mathcal N\le ae+n-r-1\le aE+n-r-1.
\]
Since $g$ is fixed and $E$ is unbounded, we conclude that $a(Y,H)\le a$.

The same bound holds over $\overline\Q$ by invariance of bigness under base change after an ample
perturbation. Apply Theorem~\ref{th:count} with $U=X$, using $\deg X\le\prod_i d_i$ and $a\ge1$. Count
integral lifts and add the origin.
\end{proof}
\begin{corollary}\label{cor:shared}
Let $\Phi(x,w)$ be a list of $r$ integral forms of these degrees in $m$ variables $x$ and $k$
variables $w$. Put $\phi(x)=\Phi(x,0)$, $s=\dim V^*(\phi)$ and $\sigma=\sigma(\phi)$. Under weak
Bombieri--Lang, if $2m-s-\sigma\ge3D-1$, the number of integral triples $(x,x',w)$ in the box of
radius $P$ satisfying $\Phi(x,w)=\Phi(x',w)$ is $O_{m,k,(d_i),\eps}(P^{2m+k-D+\eps})$. If $\phi$
defines a smooth projective complete intersection it suffices that $2m\ge3D+r-2$.
\end{corollary}
\begin{proof}
At $w=0$ the rank-drop locus on the difference variety is contained in
\[
 \{(x,x')\in V^*(\phi)^2:\phi(x)=\phi(x')\}.
\]
Every fibre of $\phi$ on $V^*(\phi)$ has dimension at most $\sigma$: the projective closure of any
positive-dimensional fibre meets infinity in dimension one less, inside the projectivisation of
$V^*(\phi)\cap\{\phi=0\}$. The displayed set has dimension at most $s+\sigma$. Allowing $w$ costs at
most $k$ dimensions since the rank-drop locus on the difference variety is a cone. Apply
Theorem~\ref{th:mixed}. In the smooth case $\sigma=0$, and the image of $V^*(\phi)$ has dimension at
most $r-1$ by generic smoothness in characteristic zero. Its fibres are zero-dimensional, so $s\le
r-1$.
\end{proof}
\subsection{A sharper bound for one equation}
We isolate the estimate on lines used here and in the proof of normality.
For a family $S$ of lines, write $S_p$ for the subscheme of lines through $p$.
\begin{lemma}[Endpoint estimate]\label{lem:endpoint}
Let $X\subset\PP^{n-1}_\C$ be a smooth hypersurface of degree $d\ge2$,
with $n\ge4$. Let $T$ be an integral family of pairs in $L$ whose general
pair is linearly independent. Let $S$ be the reduced closure of the
family of lines they span and $y$ the dimension of its swept variety.
If $\dim S\ge n-3$, then
\[
 E-A\le y-d+2,\qquad E-C\le y-d+2,
\]
where $E=\dim T$ and $A,C$ are the dimensions of its two projections.
In fact every dense open subset of $S$ contains a line $\ell$ with
$\dim T_{[\ell]}S_p\le y-d$ for every $p\in\ell$.
\end{lemma}
\begin{proof}
Use \cite[Proposition~2.1, (5), (6), and the proof of Theorem~1.4, (12)]{Yu}, with ambient projective
dimension $n-1$. For a line $\ell$ in a prescribed dense open there is a subbundle
\[
 M_\ell\subset N_{\ell/\PP^{n-1}},\qquad
 M_\ell\simeq\cO_\ell(1)^{y-1-b}\oplus\cO_\ell^b,\qquad b\ge d-1,
\]
with $T_{[\ell]}S\subset H^0(\ell,M_\ell)$. Indeed one may first intersect the open set $\Omega$ in
Yu's proof with the preimage of the prescribed open and then choose the smooth point of the swept
variety. In the Grassmannian tangent space $\operatorname{Hom}(L_\ell,\C^n/L_\ell)$, with $L_\ell$ the
vector space of $\ell$, deformations through $p$ vanish on the vector line of $p$. Since $M_\ell$ is a
subbundle, the allowed sections form a space of dimension at most
\[
 h^0(\ell,M_\ell(-p))=y-1-b\le y-d.
\]
This holds for every $p$ on the chosen line, including singular points of the swept variety. Choose
$\ell$ in the image of the dense open of $T$ where both projection fibres have generic dimension. With
$v$ fixed, varying the line through $[v]$ costs at most $y-d$ dimensions and varying $w\in L_\ell$
costs at most two more. Interchanging endpoints gives the other inequality.
\end{proof}
\begin{proof}[Proof of the dimension assertion of Theorem~\ref{th:maps}]
By the linear section and chain degeneration in Lemma~\ref{lem:dim}, it suffices to establish \eqref{eq:pair}
for a smooth hypersurface with $n\ge2d-1$. Write $a=n-d$ and suppose $E>2a$, so $E\ge n$. If one
vector vanishes identically then $E\le n-1$. For generically dependent non-zero vectors $E-A,E-C\le1\le
a$. Otherwise the pair spans a line, which already excludes $n=3,d=2$.

Let $S$ be the reduced closure of the family of these lines and put $m=\dim S$. The space of pairs
over a line has dimension four, hence $m\ge E-4\ge n-4$. If $m=n-4$ then $E=n$, $n=2d-1$, and the
general fibre over $S$ is dense in the space of pairs on its vector space. Both endpoints project
densely to the affine cone over the swept variety, so $A=C$. Since $A+C\ge E=n$ is bounded below by an
odd integer, $A+C\ge n+1$, proving \eqref{eq:pair}. If $m\ge n-3$, the swept dimension is $y\le n-2$.
Lemma~\ref{lem:endpoint} gives $E-A,E-C\le n-d=a$, proving \eqref{eq:pair}.
The chain count followed by the linear section argument therefore gives
$\dim W_e(F)=(n-d)e+n-1$ also for singular $F$ with $n-\sigma\ge2d-1$.
The $de+1$ equations defining $W_e(F)$ have codimension $de+1$ in
$\A^{n(e+1)}$, so they define a complete intersection.
\end{proof}
Inserting this dimension bound in the proof of Theorem~\ref{th:mixed}
gives the sharp homogeneous counting estimate for one equation at target
zero. Applying it to a difference form gives the single-equation case of
Corollary~\ref{cor:shared} under $2m-s-\sigma\ge2d-1$. We pass to all
affine fibres in Section~\ref{sec:affineproof}.

For a smooth hypersurface $X\subset\PP^{n-1}_\C$ with hyperplane class $H$,
the same argument gives $a(Y,H)\le n-d$ for every positive-dimensional integral
$Y\subseteq X$ when $n\ge2d-1$. Hase-Liu \cite[Corollary~5]{HaseFujita}
used dimensions of spaces of maps to prove $a(Y,-K_X|_Y)<1$ for proper $Y$
when $n\ge 2^d(d-1)+2$. Since $-K_X=(n-d)H$, his bound reads $a(Y,H)<n-d$.
Equality can occur at $n=2d-1$. For $d\ge3$ the smooth hypersurface
\[
 \sum_{i=1}^{d-1}(x_i^d-y_i^d)+z^d=0
\]
contains the linear space $Y=\{x_i=y_i\ (1\le i\le d-1),\ z=0\}\simeq\PP^{d-2}$,
for which $a(Y,H)=d-1=n-d$.

At $n=2d-2$ the non-singular form $\sum_{j=1}^{d-1}(x_j^d-z_j^d)$ vanishes on the subspace $x=z$ of
dimension $d-1>n-d$. Its integral points violate the counting bound for $\eps<1$, and binary forms in
this subspace violate the dimension bound for large $e$. Even at $n=2d-1$ the factor $P^\eps$ cannot
in general be replaced by a constant. On the split conic $xz=y^2$ the distinct triples $t(u^2,uv,v^2)$
with $u,v,t>0$ and $(u,v)=1$ give $\gg P\log P$ points. Indeed the number of coprime pairs with
$H/2<\max(u,v)\le H$ is $\gg H^2$, and each allows $\lfloor P/H^2\rfloor$ multipliers. Sum over dyadic
$H\le\sqrt P$.
\subsection{Normality and irreducibility of the coefficient spaces}
\begin{proposition}\label{prop:normal}
Let $f$ define a smooth projective complete intersection $X\subset\PP^{n-1}_\C$ of codimension $r$,
with $D-r>0$. Assume $n\ge3D+1$, or $r=1$ and $n\ge2d_1+1$. For all $e\ge0$ the coefficient scheme
$W_e(f)$ is a normal integral complete intersection. Consequently $\Mor_e(\PP^1,X)$ is normal and
irreducible of dimension $(n-D)e+n-r-1$.
\end{proposition}
\begin{proof}
Put $a=n-D$ and $N=n-r$. For $e=0$ the assertion follows by smoothness away from the vertex. For
$e\ge1$ use the chain $C_e$ with the equations $f(y_0)=0$ and the positive-order coefficients at
successive pairs. Call an edge bad if the $D$ gradient vectors defining $\mathcal R$ are dependent.
Away from the bad edges the Jacobian has full rank by its block triangular form. Indeed $y_0\ne0$
there, since some $d_i>1$.

Use $E,A,C$ as in \eqref{eq:pair}. For a generically good family $E-A,E-C\le a$. For a family of bad edges we claim
\begin{equation}\label{eq:bad}
 E\le a+N-2,\qquad E\le a+\tfrac12(A+C)-1.
\end{equation}
When $n\ge3D+1$ we have $E\le n+D-1\le2a-2$ by the bound for $\dim\mathcal R$. Use $A+C\ge E$ and $N\ge a$.

For a hypersurface with $n\ge2d+1$, suppose first that the pair is generically dependent or that its
lines form a family of dimension $m\le n-4$. Then $E\le n\le2a-1$. As $a\ge3$, this gives the first
bound and also the second unless $E=n=2a-1$. In this case $A=C$: for independent pairs $m=n-4$ and the
space of pairs has all four dimensions over a general line, while for dependent pairs of dimension $n$
both projections have dimension $n-1$. Thus $A+C\ge n+1$ by parity.

It remains to treat $m\ge n-3$. The swept dimension satisfies $y\le n-3$. Otherwise the lines cover
$X$, and generic smoothness of evaluation shows that $N_{\ell/X}$ on a general line is generically
generated by its global sections. Its splitting has no negative summands, so $H^1(N_{\ell/X}(-1))=0$.
The normal sequence twisted by $\cO_\ell(-1)$ gives a surjection $\C^{n-2}\to H^0(\ell,\cO_\ell(d-1))$
induced by the partial derivatives on the line. Thus the $d$ gradient coefficient vectors are
independent, contrary to badness. Lemma~\ref{lem:endpoint} now gives $E-A,E-C\le y-d+2\le a-1$. Since
$A,C\le y+1\le N-1$, this proves \eqref{eq:bad}.

Stratify chains according to their bad edges. For an integral family with at least two bad edges the
dimension sum in Lemma~\ref{lem:dim} saves at least two dimensions by the second bound in
\eqref{eq:bad}. For exactly one bad edge, project to it first and adjoin successive vertices outwards.
Each costs at most $a$ dimensions, so the first bound gives the same saving. The rank-deficient locus
on the chain has dimension at most $ae+N-2$.

Degenerate each component of the rank-deficient locus in $W_e$ as in Lemma~\ref{lem:dim}. For
$\lambda\ne0$ row and column scalings preserve Jacobian rank. At $\lambda=0$ the maximal minors of the
scaled Jacobian still vanish, giving rank deficiency for the chain equations. The dimension comparison
bounds the original rank-deficient locus by $ae+N-2$. The dimension formula makes $W_e$ a complete
intersection and hence gives Serre's condition $S_2$. The Jacobian estimate gives
regularity in codimension one. Serre's criterion gives normality, and the connected cone is integral. Its
projectivisation has nonempty primitive locus: for $e\ge1$ compose a degree-$e$ map onto $\PP^1$ with
a line in $X$. Such a line exists because the space of second vectors through a given non-zero vector
on the cone has dimension at least $a>1$.
\end{proof}
For a smooth hypersurface with $n=2d$, the stratum $(y_0,0,y_2)$ in $C_2$
has dimension $2(n-1)=2a+N-1$, and the differential of the middle equation
$F(y_1)=0$ vanishes there. Thus the singular locus of the special fibre
has codimension at most one, so the preceding proof of normality breaks
down. For the smooth quadric
$X=\PP^1\times\PP^1\subset\PP^3$ with hyperplane bundle $\cO(1,1)$, degree-two maps have bidegrees
$(2,0),(1,1),(0,2)$. All three occur, and the bidegree is locally constant in families. Thus
$\Mor_2(\PP^1,X)$ is reducible. So is $W_2$, whose distinct cone components meet at the origin,
precluding normality there.

For $n=2d$ and $d\ge3$ we approach the singular locus of $W_e(F)$
through the images of the maps. When $e\ge1$, the tuples mapping into
any fixed proper subvariety of $X$ have codimension at least two.

\begin{proposition}\label{prop:normal2d}
Let $d\ge3$ and $n=2d$. Let $X=\{F=0\}\subset\PP^{n-1}_{\C}$ be a
smooth hypersurface of degree $d$. For every $e\ge0$ the scheme $W_e(F)$
is normal and integral. Consequently $\Mor_e(\PP^1,X)$ is normal and
irreducible of dimension $de+2d-2$.
\end{proposition}
\begin{proof}
Put $a=d$, $N=2d-1$ and $D_e=ae+N$. By the dimension assertion of
Theorem~\ref{th:maps}, $W_e(F)$ is a complete intersection of dimension
$D_e$. For $e=0$ the cone is smooth away from its vertex, so the result
follows from Serre's criterion. Suppose $e\ge1$.

For a nonempty closed subvariety $Y\subsetneq X$, let $W_e(Y)$ denote
the locus in $S_e^n$ on which every homogeneous equation of $Y$ vanishes
identically as a binary form. We claim that
\[
 \dim W_e(Y)\le D_e-2.
\]
Apply the coefficient degeneration of Lemma~\ref{lem:dim} to homogeneous
generators of the ideal of $Y$. The weights $w_j=j(j-1)/2$ are the same
for every generator, whatever its degree. Thus $\dim W_e(Y)$ is at most
the dimension of the space of chains for which $sy_{i-1}+ty_i$ lies in
the affine cone over $Y$ for all $s,t\in\C$ and $1\le i\le e$.
This step requires no smoothness assumption on $Y$.

For a component $T$ of this chain space let $A_i$ and $E_i$ be the dimensions
of the closures of its projections onto $y_i$ and $(y_{i-1},y_i)$,
respectively. Since $\dim Y\le n-3$, each $A_i\le N-1$. Applying
\eqref{eq:pair} on $X$ to each edge gives
\[
 \dim T\le A_0+\sum_{i=1}^e(E_i-A_{i-1})
 \le ae+\tfrac12(A_0+A_e)\le D_e-1.
\]
If $\dim T=D_e-1$, then $A_0=A_e=N-1$ and equality holds in
\eqref{eq:pair} at every edge. In particular $2E_1=2a+A_0+A_1$.
Since $E_1\le A_0+A_1$ and $A_1\le A_0$, we obtain
\[
 E_1\ge2a=n,\qquad E_1-A_1\ge a.
\]
Since $y_0$ is generically non-zero, dependence of the first pair would
give $E_1\le A_0+1=N<n$. Thus the first pair is generically independent.
Let $m$ be the dimension of the family of lines spanned by these pairs.
If $m\ge n-3$, the swept variety lies in $Y$ and has dimension at most
$n-3$. Lemma~\ref{lem:endpoint} gives $E_1-A_1\le n-3-d+2=a-1$,
a contradiction. Otherwise $n\le E_1\le m+4\le n$, so $E_1=n$ and the
general fibre over a line is dense in the four-dimensional space of
pairs on its vector space. Both endpoint projections are therefore
dense in the affine cone over the swept variety. Hence $A_0=A_1$, and
$2E_1=2a+A_0+A_1$ gives $A_0=a$, contrary to $A_0=2d-2>d$.
This proves the claim.

Choosing a common zero in $\PP^1$ and dividing out the corresponding
linear factor leaves a tuple in $W_{e-1}(F)$. Thus the locus of
non-primitive tuples has dimension at most
$1+D_{e-1}=D_e-(d-1)\le D_e-2$.

Let $Z$ be an irreducible component of the singular locus of $W_e(F)$,
with its reduced structure, and suppose that its primitive open subset
$Z^\circ$ is nonempty. If the evaluation map $Z^\circ\times\PP^1\to X$
were dominant, its differential would be surjective at a general pair
$(f,p)$ by generic smoothness. We also write $f$ for the map represented
by the tuple. Varying the tuple gives global sections of $f^*T_X$.
Since $T_{\PP^1}$ is globally generated, the contribution from varying
$p$ also lies in the image of $H^0(\PP^1,f^*T_X)$ under evaluation at
$p$. Thus $f^*T_X$ is generated at $p$ by global sections, so its
splitting on $\PP^1$ has no negative summand
(cf.~\cite[Proposition~2.12(b)]{Debarre}). In particular
$H^1(\PP^1,f^*T_X)=0$.

Since $H^1(\PP^1,\cO_{\PP^1})=0$ as well, the pullbacks of the Euler
and normal sequences give surjections
\[
 S_e^n\longrightarrow H^0(\PP^1,f^*T_{\PP^{n-1}})
 \longrightarrow S_{de}.
\]
Their composite $h\mapsto\sum_i h_i\,\partial_iF(f)$ is the differential
of the coefficient equations. Surjectivity contradicts singularity at
$f$. Hence the closure $Y$ of the evaluation image is proper in $X$.
Since $Z^\circ\subset W_e(Y)$, the same holds for $Z$ by closure.
Our claim gives $\dim Z\le D_e-2$.

Thus $W_e(F)$ is regular in codimension one. As a complete intersection
it satisfies $S_2$, so Serre's criterion gives normality. The cone is
connected, hence integral. The bound for tuples with a common zero
shows that $\Mor_e(\PP^1,X)$ is a nonempty open subset of its
projectivisation. It is therefore normal and irreducible of dimension
$D_e-1$.
\end{proof}

\subsection{Uniform bounds for all affine fibres}\label{sec:affineproof}
\begin{proof}[Proof of Theorem~\ref{th:affine}]
Clear denominators, scaling the targets accordingly. Put $a=n-D$ and fix $h\ge1$. Let $G_i(x,t)$ be
the degree-$d_i$ homogenisation of $g_i(x)-b_i$. In $\PP^{hn}$ let $Z$ be given by $G_i(x_j,t)=0$ for
$1\le i\le r$, $1\le j\le h$, using one coordinate $t$ for all blocks. At $t=0$ the affine cone is a
product of $h$ copies of $\{f=0\}$. Thus the section at infinity is geometrically integral as a
variety, of dimension $h(n-r)-1$, and the block Jacobian has full rank on a dense open there.
Every geometric component of $Z$ has dimension at least $h(n-r)$, so its intersection with
the hyperplane at infinity contains the whole section. At a general point of the section
$Z$ is smooth of dimension $h(n-r)$. Hence $Z_{\overline\Q}$ has a unique component
and is generically reduced. Its $hr$ defining equations have codimension $hr$, so it is a
complete intersection and has no embedded associated primes. It is therefore reduced,
and $Z$ is geometrically integral.

For binary forms $x_j,t$ of degree $e$, the solution locus is a cone. Intersecting with $t=0$ costs at
most $e+1$ dimensions on each component and leaves $W_e(f)^h$, so the dimension is at most
$h(ae+n-r)+e+1$. Hence $\dim\Mor_e(\PP^1,Z)\le(ha+1)e+h(n-r)$.
The comparison in the proof of Theorem~\ref{th:mixed} now bounds the Fujita
invariant of every positive-dimensional integral subvariety of $Z_{\overline\Q}$
by $ha+1$. If $M$ is the count, ordered
$h$-tuples give $M^h$ distinct points of height at most $P$ with $t=1$. Use $\deg Z\le(\prod_i d_i)^h$
and Theorem~\ref{th:count} with error exponent one to obtain $M^h\ll_{n,(d_i),h}P^{ha+2}$. Take
$h\ge2/\eps$.
\end{proof}

\section{A second moment on the minor arcs}
We use the maximum norm on boxes and write $\|\alpha\|$ for distance to the nearest integer. The $C^L$
norm includes all derivatives through order $L$.
\subsection{Ranks of polar systems}
\begin{lemma}\label{lem:polar}
Let forms $f_1,\ldots,f_h$ of degrees $d_i\ge1$ in $n$ variables define a smooth projective complete
intersection of codimension $h$. For a general $n\times s$ matrix $V$, form the list $\Phi$ of
\[
 C_{i,\nu}(x)=[t^\nu]f_i(x+Vt),\qquad |\nu|<d_i .
\]
If $r$ is its length then $\dim V^*(\Phi)\le r+h-2$ over $\C$.
For an arbitrary form $F$ of degree $d\ge2$ with affine critical locus of
dimension $\sigma$, the analogous polar list satisfies
$\dim V^*(\Phi)\le r-1+\sigma$. For integral forms one may take $V$ integral.
\end{lemma}
\begin{proof}
The zero cone of a non-zero constant combination of gradients of original forms of a single degree has
dimension at most $h-1$. Euler's identity makes the corresponding combination of forms vanish there.
After a change of basis intersect with the other $h-1$ equations, leaving at most the origin by
smoothness.

Fix $[\lambda]\in\PP^{r-1}$ and consider $\sum_{i,\nu}\lambda_{i,\nu}[t^\nu]\nabla f_i(x+Vt)=0$ in
$(x,V)$. Let $g$ be the largest degree involved. If $g=1$ there are no solutions. Otherwise take the
degree-$(g-1)$ parts, allowing zero parts. On the subspace given by $V_j=c_jx$ for all columns these
become
\[
 \sum_{i:d_i=g}\left(\sum_\nu\lambda_{i,\nu}
 \binom{g-1}{\nu_1,\ldots,\nu_s,g-1-|\nu|}c^\nu\right)\nabla f_i(x)=0.
\]
Choose $c$ so at least one coefficient is non-zero. Imposing $ns$ linear conditions through the origin
leaves dimension at most $h-1$, so the common zero cone of the top parts has dimension at most
$ns+h-1$. Intersecting the projective closure with infinity gives this bound also for the original
equations. Varying $[\lambda]$ costs at most $r-1$ dimensions. Project to $V$ and use the fibre
dimension theorem and Zariski density of integral matrices.
For a single form of degree $d\ge2$, the slice $V_j=c_jx$ leaves a
non-zero multiple of $\nabla F(x)$. Its zero cone has dimension $\sigma$,
so the same argument gives $r-1+\sigma$.
\end{proof}
\subsection{Averaging the linear coefficients}
For $P\ge2$ put
\[
 L_P(\alpha)=P^{-1}\sum_{|u|\le P}\min\{1,(P^{d-1}\|u\alpha\|)^{-1}\},
\]
with summand one for integral $u\alpha$. If $(a,q)=1$ and $|\alpha-a/q|\le q^{-2}$, then
\begin{equation}\label{eq:LP}L_P(\alpha)\ll(q^{-1}+P^{-1}+qP^{-d})\log(2q).\end{equation}
For $q\ge2$, within an interval of length less than $q/2$ the multiples of $\alpha$ are separated
modulo one by at least $1/(2q)$. Summing by distance to zero gives $O(1+qP^{1-d}\log(2q))$ on each of
$O(1+P/q)$ intervals. For $q=1$ use the trivial bound. On $\Darc$, Dirichlet approximation with
parameter $\lceil2P^{d-1+\rho}\rceil$ gives $q\gg P^{1-\rho}$. Hence
\begin{equation}\label{eq:LPminor}L_P(\alpha)\ll P^{-1+\rho}\log P\qquad(\alpha\in\Darc).\end{equation}
\begin{proposition}\label{prop:second}
Assume weak Bombieri--Lang. If $F$ satisfies \eqref{eq:rankcond} with
$M,s,r,D$ as in Theorem~\ref{th:asym}, then
\[
 \int_{\Darc}|S_w(\alpha)|^2\dd\alpha\ll_{F,s,\eps}\|w\|_{C^{n+1}}^2P^{2n-d-s(1-\rho)+\eps}
\]
for smooth weights supported in a fixed compact box.
\end{proposition}
\begin{proof}
Choose $V$ by Lemma~\ref{lem:polar}. The polars $(C_\nu)_{|\nu|<d}$ have length $r$, rank-drop
dimension at most $r-1+(n-M)$, and degree sum
\[
 \sum_{|\nu|<d}(d-|\nu|)=\sum_{j=0}^{d-1}\binom{s+j}{s}=D .
\]
Translate the sum by $Vt$ and average over $t\in[1,P]^s\cap\Z^s$. All new base points satisfy
$\|x\|_\infty\le CP$ for a fixed $C$. Fourier inversion of $w((x+Vt)/P)$ separates $x,t$ into linear
twists. Since $\|\widehat w\|_1\ll\|w\|_{C^{n+1}}$, Minkowski reduces matters to bounding $\lfloor
P\rfloor^{-s}\sum_b A_b(\alpha)T_b(\alpha)$ uniformly in real linear forms $\ell_1,\ell_2$, where
\begin{align*}
 A_b(\alpha)&=\sum_{\substack{\|x\|_\infty\le CP\\ C_\nu(x)=b_\nu,\ 0<|\nu|<d}}e(\alpha F(x)+\ell_1(x)),\\
 T_b(\alpha)&=\sum_{t\in[1,P]^s\cap\Z^s}e\left(\alpha F(Vt)+\alpha\sum_{0<|\nu|<d}b_\nu t^\nu+\ell_2(t)\right).
\end{align*}
The $b$ range over the full integral box $|b_\nu|\le C'P^{d-|\nu|}$, of size $\ll P^{D-d}$.
In Corollary~\ref{cor:shared} each of the two rank-drop dimensions
is at most $r-1+(n-M)$, so \eqref{eq:rankcond} suffices. Orthogonality
and that corollary without shared variables give
\begin{equation}\label{eq:A}\int_\T\sum_b|A_b(\alpha)|^2\dd\alpha\ll P^{2n-D+\eps}.\end{equation}
Equality of $b$ accounts for the nonconstant powers of $t$, and integration accounts for $C_0=F$.
Expand $|T_b|^2$ and sum first over the linear coefficients $b_{\mathbf e_i}$. The $i$th geometric sum
is
$\ll P^{d-1}\min\{1,(P^{d-1}\|\alpha(t_i-t_i')\|)^{-1}\}$. Sum other coefficients trivially and count
at most $P^s$ pairs for each difference. Thus
\begin{equation}\label{eq:T}\sum_b|T_b(\alpha)|^2\ll P^{D-d+2s}L_P(\alpha)^s.\end{equation}
Apply Cauchy--Schwarz in $b$, then \eqref{eq:LPminor}, \eqref{eq:A} and \eqref{eq:T}. The powers from
the total degree of the auxiliary forms cancel.
\end{proof}

\section{The main term for one form}\label{sec:major}
For $(a,q)=1$ and $w$ smooth and compactly supported, put
\begin{align*}
 A(q,a)&=q^{-n}\sum_{x\bmod q}e(aF(x)/q),&
 I_w(\gamma)&=\int_{\R^n}w(u)e(\gamma F(u))\dd u,\\
 \Sfr_F(b)&=\sum_{q\ge1}\sideset{}{^*}\sum_{a\bmod q} A(q,a)e(-ab/q),&
 \Jfr_{F,w}(y)&=\int_\R I_w(\gamma)e(-y\gamma)\dd\gamma.
\end{align*}
The star restricts the sum to reduced residues. For $B=[-1,1]^n$ and
$\Box=\mathbf 1_B$ we use the same formulae for $I_\Box$ and $\Jfr_{F,\Box}$.
In Lemma~\ref{lem:boxintegral} we give conditions under which the singular
integral converges absolutely and prove, uniformly in $y\in\R$, that
\begin{equation}\label{eq:boxdensity}
 \Jfr_{F,\Box}(y)=\lim_{\delta\to0^+}\frac{1}{2\delta}
 \vol\{u\in B:|F(u)-y|<\delta\}.
\end{equation}
\begin{lemma}\label{lem:major}
Suppose $F$ is non-singular and $n>2d$. For smooth $w$ supported in a fixed compact box, the series and
integral converge absolutely with power savings in the tails, uniformly in the targets. For
$0<\rho<1/8$, some $\eta>0$ and a fixed integer $L$,
\[
 \int_{\T\setminus\Darc}S_w(\alpha)e(-b\alpha)\dd\alpha
 =P^{n-d}\Sfr_F(b)\Jfr_{F,w}(b/P^d)+O_{F,\rho}(\|w\|_{C^L}P^{n-d-\eta}).
\]
\end{lemma}
\begin{proof}
We have $|A(q,a)|\ll_{F,\eps}q^{-n/d+\eps}$. At a good prime $p\nmid d$, use
\cite[Théorème~8.4]{Deligne} for $q=p$. For $q=p^h$, $h\ge2$, averaging shifts by $p^{h-1}v$ kills all
primitive vectors by non-singularity. The others contribute $p^{-n}A(p^{h-d},a)$ if $h>d$, and $p^{-n}$
for $2\le h\le d$. At each remaining prime, compactness bounds the minimum valuation of the gradient
components on primitive $p$-adic vectors by a constant $B_p$. For $h\ge2B_p+2$ average shifts by
$p^{h-B_p-1}v$, with $v$ modulo $p^{B_p+1}$. Higher Taylor terms vanish modulo $p^h$ and the primitive
vectors are killed. The finitely many initial cases affect the constant. Apply the Chinese remainder
theorem, absorbing a constant to the power of the number of prime divisors into $O_\eps(q^\eps)$.

On a dyadic shell $|u|\asymp r$, insert a smooth partition and scale by $r$. Integration by parts $N$
times, using the nonvanishing gradient on the fixed annulus, bounds the contribution by
$\ll_{F,N}\|w\|_{C^N}r^n(1+|\gamma|r^d)^{-N}$. With $N>n/d$ summation gives
$|I_w(\gamma)|\ll_{F,N}\|w\|_{C^N}(1+|\gamma|)^{-n/d}$.

Put $X=P^{1-\rho}$. The complementary arcs have $q\le X$, $\alpha=a/q+\beta$ and $|\beta|P^d\le
X/q-1$. They are disjoint since $2X^2<P^d$ for large $P$. Poisson summation in residue classes gives,
for $N>n$,
\[
 S_w(\alpha)=P^n A(q,a) I_w(P^d\beta)+O_{F,N}(\|w\|_{C^N}P^{n-\rho N}).
\]
Indeed, before multiplication by $P^n$, the contribution of non-zero frequencies $Ph/q$ is
$\ll_{F,N}\|w\|_{C^N}\sum_{h\ne0}(q(1+P^d|\beta|)/(P|h|))^N$. Take $N$ sufficiently large, set
$\gamma=P^d\beta$, and extend using the series tail for $q>X^{1/2}$ and the integral tail for
$|\gamma|>X^{1/2}-1$ otherwise.
\end{proof}
By orthogonality the Euler factor at $p$ is the limit of $p^{-h(n-1)}$ times the number of solutions
modulo $p^h$. A non-singular $p$-adic zero at target zero scales to an integral zero and gives positive
density by lifting. Absolute convergence gives positivity of the product when all local factors are
positive. Fourier inversion identifies $\Jfr_{F,w}$ with the continuous density of the pushforward of
$w(u)\dd u$ by $F$. A non-singular real zero scales into the interior of the unit box and gives
positive density there.

\section{Dilated differencing and the exceptional set}
We use the denominator scale in the proof of \cite[Proposition~3.1]{Diao} before its final
simplification, to balance the measure of the exceptional set against Proposition~\ref{prop:second}.
\begin{lemma}\label{lem:exception}
Let $F$ be an integral form of degree $d\ge2$ with affine critical
locus of codimension $M$, and let $w\in C_c^\infty((-1,1)^n)$. For $1\le T\le P^{1/2}$ put
\[
 R_i=P^{i+2}T^{-(2^{i+2}-2)}\quad(0\le i\le d-2),\qquad R_*=\max_i R_i.
\]
There is a measurable $\mathcal E\subset\T$, independent of $w$, such that
\[
 |\mathcal E|\ll_{d,\eps}P^{d+\eps}R_*^{-2},\qquad
 \sup_{\alpha\notin\mathcal E}|S_w(\alpha)|\ll_F\|w\|_{C^{n+1}}P^n T^{-M}.
\]
\end{lemma}
\begin{proof}
Set $H_i=T^{2^i}$ and let $k$ be the largest integer in $[0,d-2]$ with $H_k\le P^{1/2}$. Since
$R_i/R_{i-1}=P/H_i^2$ for $i\ge1$,
\[
 R_*=R_k=Q\prod_{i=1}^k(P/H_i),\qquad Q=(P/H_k)^2 .
\]
Let $\mathcal Q$ consist of the integers $q=pm_1\cdots m_k$ with $p$ prime in $(Q,2Q]$ and $m_i$ prime
in $(P/(2H_i),P/H_i]$. Take $\mathcal E$ to be the complement of the intervals of radius $P^{-d}$
about reduced fractions $a/q$ with $q\in\mathcal Q$.

For the pointwise claim use \cite[Proposition~2.1]{Diao}, writing $P$ for their $B$. Normalise
$\|w\|_{C^{n+1}}\le1$. For $\alpha=a/q+\beta$ the weight $w(u)e(\beta P^dF(u))$ has bounded support
and bounded $C^{n+1}$ norm since $|\beta|P^d\le1$. Each differencing step multiplies a translate of
the current weight by its conjugate, with translation of maximum norm at most one. The bounds are
uniform for at most $d-2$ steps, and these suffice in \cite[Lemmas~2.2--2.4]{Diao} also for complex
weights. Rescale to obtain the result.

For the measure bound compare \cite[(3.7)]{Diao}. We have $q\asymp_d R_*$ and $\varphi(q)\gg_d q$.
Since $Q\ge P$ and there are at most $k!$ orderings of the smaller primes, the prime number theorem
gives $\#\mathcal Q\gg_d R_*/(\log P)^{k+1}$. Let $I$ be the indicator of $\|\alpha\|\le P^{-d}$ and
$Z$ the sum of its translates by these fractions. Its mean $\overline Z$ is $\gg_d P^{-d}R_*^2/(\log
P)^{k+1}$. For $h\ne0$, the Ramanujan sum formula gives
\[
 |\widehat Z(h)|\le|\widehat I(h)|\sum_{q\in\mathcal Q}\sum_{l\mid(q,h)}l
 \ll R_*\tau(|h|)\min(P^{-d},|h|^{-1}).
\]
Since $Z$ vanishes on $\mathcal E$, Parseval and the divisor bound yield
\[
|\mathcal E|\overline Z^{\,2}\le\sum_{h\ne0}|\widehat Z(h)|^2\ll_{d,\eps}R_*^2P^{-d+\eps},
\]
as required.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:asym} for smooth weights]
Put $b_j=2^{j+2}-2$ and $\kappa=2b_j/M$. By \eqref{eq:valuecond} we have $2(d-j-2)<s(1-\kappa)$, in
particular $\kappa<1$. Choose $0<\rho<1/8$ and $u>0$ with
\begin{equation}\label{eq:balance}
 2(d-j-2)<u(1-\kappa),\qquad u<s(1-\rho).
\end{equation}
Take $L\ge n+1$, and for $w\ne0$ set $f(\alpha)=|S_w(\alpha)|/(CP^n\|w\|_{C^L})$ and $U=P^{-u}$. Take
$C$ at least the pointwise constant in Lemma~\ref{lem:exception}. Proposition~\ref{prop:second} gives
\[
 \int_{\Darc\cap\{f>U\}}f\dd\alpha\le U^{-1}\int_{\Darc}f^2\dd\alpha
 \ll_{F,\rho,\eps}P^{-d-s(1-\rho)+u+\eps}.
\]
When $P^{-M/2}\le v\le1$, take $T=v^{-1/M}$. The bound $R_*\ge R_j$ gives
\[
\meas\{f>v\}\ll_{d,\eps}P^{d+\eps-2(j+2)}v^{-\kappa},
\]
whence
\[
 \int_{\{f\le U\}}f\dd\alpha\le\int_0^U\meas\{f>v\}\dd v
 \ll_{n,d,\eps}P^{-M/2}+P^{d+\eps-2(j+2)}U^{1-\kappa}.
\]
By \eqref{eq:Mexcess}, condition \eqref{eq:rankcond} gives $M\ge4(d-1)+1>2d$.
Each estimate therefore saves a fixed power over $P^{-d}$ by \eqref{eq:balance}, for small $\eps$.
It follows that $\int_{\Darc}|S_w|\ll_F\|w\|_{C^L}P^{n-d-\eta}$ for some $\eta>0$, also trivially for $w=0$.
Multiplication by $e(-b\alpha)$ preserves the bound uniformly in $b$. Proposition~\ref{prop:singmajor} below evaluates the complementary
arcs. Orthogonality now gives \eqref{eq:HL}.
\end{proof}
\subsection{The exponential base}\label{sec:base}
Let $c$ be the unique solution in $(0,1)$ of
\[
 (1+c)\log(1+c)-c\log c=(1-c/2)\log2,\qquad C_*=2^{1-c/2}.
\]
The sides are respectively increasing and decreasing, with opposite order
at the endpoints. Numerically $c=0.24036389\ldots$ and
$C_*=1.84014321\ldots$. For large $d$ choose
\[
 s=\left\lfloor cd+\frac{\log d}{2\log 2}\right\rfloor,\qquad
 j=d-\lfloor s/2\rfloor-1 .
\]
The logarithmic correction balances the two conditions in
Theorem~\ref{th:asym} more closely. We have $0\le j\le d-2$ and
$j+2+s/2-d\ge1$. Write $H(t)=(1+t)\log(1+t)-t\log t$.
Stirling's formula and concavity give
\[
 \binom{d+s-1}{s}\ll d^{-1/2}\exp(dH(s/d))
 \ll C_*^d\,d^{-1/2+H'(c)/(2\log 2)} .
\]
Indeed $H(c)=\log C_*$ and $H'(c)=\log((1+c)/c)<\tfrac52\log2$,
using $c>0.23$. Thus $r\ll d^{3/4}C_*^d$ and
$D=(d+s)r/(s+1)\ll r$. On the other hand,
\[
 (2^{j+2}-2)s\ll d\,2^{d-s/2}\ll d^{3/4}C_*^d .
\]
It follows that $M\ge C_0d^{3/4}C_*^d$ suffices with an absolute
constant $C_0$. Increasing $C_0$ covers the bounded degrees by taking
$s=1$, $j=d-2$. In particular $M\ge1.841^d$ suffices for all
sufficiently large $d$.

If $M$ were polynomial in $d$, \eqref{eq:valuecond} and $j\le d-2$ would imply $2^{j+2}-2<M/2$, so
$j=O(\log d)$. Positivity on the right of \eqref{eq:valuecond} would force $s>2d-O(\log d)$, whereas
even $s=d$ gives exponentially many polars, contradicting \eqref{eq:rankcond}. Cauchy--Schwarz with
the second moment alone would also need $s>d$ for a power saving. A polynomial range would therefore
require a different ingredient, such as averaging the linear coefficients without fixing all higher
ones.
\subsection{Removing the weight}\label{sec:box}
The next lemma establishes absolute convergence of the unweighted singular integral. It applies to Theorem~\ref{th:asym} by \eqref{eq:Mexcess} and to Theorem~\ref{th:blocks}
by non-singularity.
\begin{lemma}\label{lem:boxintegral}
Let $F$ be a real form of degree $d\ge2$ and put
\[
M=n-\dim_\C\{x\in\A^n:\nabla F(x)=0\}.
\]
Suppose that $F$ is non-singular and $n>2d$, or that $M\ge4(d-1)+1$.
Then
\[
 I_\Box(\gamma)\ll_F(1+|\gamma|)^{-1-1/d},\qquad
 \int_{|\gamma|>T}|I_\Box(\gamma)|\dd\gamma\ll_F T^{-1/d}
 \quad(T\ge1).
\]
Moreover, for $0<\delta\le1$,
\[
 \sup_{y\in\R}\left|
 \frac{\vol\{u\in B:|F(u)-y|<\delta\}}{2\delta}
 -\Jfr_{F,\Box}(y)\right|\ll_F\delta^{1/d}.
\]
In particular \eqref{eq:boxdensity} holds for every $y\in\R$.
\end{lemma}
\begin{proof}
Let $E$ be $B$ or a face of codimension one. Choose a unit vector $v$
parallel to $E$ with $F(v)\ne0$. Otherwise $F$ has a linear factor and
the common zeros of the two factors give $M\le2$. Since $\partial_v^dF=d!F(v)$,
for $|\gamma|\ge1$ and $a\in C^1(E)$ we have
\[
 \left|\int_E a(x)e(\gamma F(x))\dd x\right|
 \ll_F |\gamma|^{-1/d}\|a\|_{W^{1,1}(E)},
\]
with the induced measure and tangential derivatives on a face. Indeed,
van der Corput's lemma on line segments parallel to $v$, followed by
partial integration and Fubini's theorem, gives this bound with
$\int_E|\partial_v a|+\int_{\partial E}|a|$ in place of the Sobolev norm.
The trace bound $\int_{\partial E}|a|\ll_n\|a\|_{W^{1,1}(E)}$ follows
by integration along the coordinate axes.

Put $V_\eps=\nabla F/(\eps^2+|\nabla F|^2)$, using the Euclidean norm.
We have \mbox{$\|V_\eps\|_{W^{2,1}(B)}\ll_F1$} uniformly in $\eps>0$.
Indeed, for non-singular $F$ we have $|\nabla F(x)|\asymp_F |x|^{d-1}$, so
$|D^jV_\eps(x)|\ll_F |x|^{1-d-j}$ for $0\le j\le2$.
These bounds are integrable since $n>2d$. In the other case the
restriction argument in the proof of Proposition~\ref{prop:singmajor}
gives a log canonical threshold of at least $M/(d-1)>3$ for the
gradient ideal over $\C$. The real change of variables there applies
to any real form, so $|\nabla F|^{-3}\in L^1(B)$. The claim now follows
by differentiating, as $|D^jV_\eps|\ll_F|\nabla F|^{-1-j}$
on $B$ away from the critical locus for $0\le j\le2$.

Writing $\nu$ for the outward unit normal, the divergence theorem gives
\begin{align*}
 2\pi i\gamma\int_B \frac{|\nabla F|^2}{\eps^2+|\nabla F|^2}
 e(\gamma F)\dd x
 &=\int_{\partial B}(V_\eps\cdot\nu)e(\gamma F)\dd S-\int_B(\operatorname{div}V_\eps)e(\gamma F)\dd x.
\end{align*}
Applying the trace bound to $V_\eps$ and its first derivatives gives
$\|V_\eps\cdot\nu\|_{W^{1,1}(E)}\ll_F1$ on each face. Thus the right
hand side is $O_F(|\gamma|^{-1/d})$. Since the critical locus has measure
zero, dominated convergence as $\eps\to0$ gives the decay estimate.
The tail bound follows by integration.

To prove \eqref{eq:boxdensity}, let $\mu$ be the pushforward under $F$
of Lebesgue measure on $B$. Its Fourier transform
\[
 \widehat\mu(\gamma)=\int_\R e(-\gamma t)\dd\mu(t)=I_\Box(-\gamma)
\]
belongs to $L^1(\R)$ by the decay estimate. By Fourier inversion for
finite measures, $\mu$ has continuous density $J=\Jfr_{F,\Box}$.
The decay estimate also gives
\[
 |J(y+t)-J(y)|\ll_F\int_\R
 \frac{\min\{1,|t\gamma|\}}{(1+|\gamma|)^{1+1/d}}\dd\gamma
 \ll_F |t|^{1/d}.
\]
Consequently, for every $y\in\R$ and $0<\delta\le1$,
\[
 \frac{\vol\{u\in B:|F(u)-y|<\delta\}}{2\delta}
 =\frac{1}{2\delta}\int_{-\delta}^{\delta}J(y+t)\dd t
 =J(y)+O_F(\delta^{1/d}).
\]
Letting $\delta\to0^+$ proves \eqref{eq:boxdensity}.
\end{proof}

Write $J=\Jfr_{F,\Box}$. By homogeneity the density for $rB$ is
$r^{n-d}J(y/r^d)$. Since $J$ is H\"older continuous of exponent $1/d$ and
has compact support, this differs from $J(y)$ by $O_F(|r-1|^{1/d})$
uniformly in $y$ for $1/2\le r\le2$.

For $0<h<1/4$ choose smooth weights of $C^L$ norm $O(h^{-L})$ with
\[
 \mathbf 1_{(1-h)B}\le w_-\le\mathbf 1_B\le w_+\le\mathbf 1_{(1+h)B}.
\]
The continuous densities satisfy the same inequalities, so
$\Jfr_{F,w_\pm}(y)=J(y)+O_F(h^{1/d})$ uniformly in $y$.
Applying the smooth formula at scale $2P$ with weight $u\mapsto w(2u)$
extends it to weights supported in $(-2,2)^n$ with error
$O_F(\|w\|_{C^L}P^{n-d-\eta})$.
Since the singular series is uniformly bounded, sandwiching the count gives
an error $\ll_F P^{n-d}(h^{1/d}+h^{-L}P^{-\eta})$. Taking
$h=P^{-\eta/(L+1/d)}$ gives an error $O_F(P^{n-d-\eta/(dL+1)})$
and completes the proof of Theorem~\ref{th:asym}.

\section{Systems and interactions between two blocks}
Let $\mathbf F$ comprise $R\ge1$ integral forms of degree $d\ge2$ in $n$ variables defining a smooth
projective complete intersection of codimension $R$. Use smooth weights of fixed compact support.
Replace scalar phases in Section~\ref{sec:major} by dot products: $\alpha\in\T^R$, $\mathbf b\in\Z^R$,
the singular series sums over primitive residue vectors and the singular integral is over $\R^R$. Put
\[
 E_w(P;\mathbf b)=N_w(P;\mathbf b)-P^{n-Rd}\Sfr_{\mathbf F}(\mathbf b)\Jfr_{\mathbf F,w}(\mathbf b/P^d).
\]
In this section assume $n>2d$ for $R=1$ and $n\ge(4R+3)(d-1)+R$ for $R\ge2$. For $h$ forms $f$ of
degrees $d_i$ in $m$ variables defining a smooth complete intersection, put $r_f=\sum_i d_i$ and
$D_f=\sum_i d_i(d_i+1)/2$. Our hypothesis for translating in one direction is
\begin{equation}\label{eq:one}2m-2(r_f+h-2)\ge3D_f-1.\end{equation}
\begin{theorem}\label{th:weakmean}
Assume weak Bombieri--Lang. If $\mathbf F$ satisfies \eqref{eq:one}, then for each fixed $C>0$ and some $\eta>0$,
\[
 \sum_{\|\mathbf b\|_\infty\le CP^d}|E_w(P;\mathbf b)|^2\ll_{\mathbf F,w,C}P^{2n-Rd-\eta}.
\]
The error is $O(P^{n-Rd-\eta/4})$ with at most $O(P^{Rd-\eta/2})$ exceptions. The condition on $n$ is
of order $Rd^2$.
\end{theorem}
For a pointwise result consider
\begin{equation}\label{eq:interaction}
 \mathbf F(x,y)=G(x)+J(y)+\Psi(A(x),B(y)),
\end{equation}
where the blocks have lengths $m,l$, each of $G,J$ comprises $R$ forms of degree $d$, and $A,B$ are
lists of forms of positive degrees less than $d$. All coefficients are integral. Each monomial of
$\Psi$ involves both groups and has weighted degree $d$ when inputs are weighted by their degrees.
Empty lists and zero interactions are allowed.
\begin{theorem}\label{th:interaction}
Assume weak Bombieri--Lang and \eqref{eq:interaction}. Suppose also that $f=(G,A)$ and $g=(J,B)$
define smooth projective complete intersections of the indicated codimensions, and that $f$ satisfies
\eqref{eq:one}. If $g$ has length $h'$ and degree sum $D'$, suppose $2l\ge3D'+h'-2$. For $h'=1$ this
may be relaxed to $l\ge d$. Then $E_w(P;\mathbf b)\ll_{\mathbf F,w}P^{n-Rd-\eta}$ uniformly in
$\mathbf b\in\Z^R$, for some $\eta>0$. For $R=1$ the conclusion holds also for the sharp box. With
both auxiliary lists empty and $R=1$ it gives \eqref{eq:HL} under \eqref{eq:twoblocks}.
\end{theorem}
\subsection{The minor arcs for systems}\label{sec:systemsminor}
Take $\theta=1/4$. Let $\Mfr$ consist of the arcs $q\le P^\theta$, $|q\alpha-\mathbf a|_\infty\le
P^{\theta-d}$ for primitive $(q,\mathbf a)$, working modulo one, and put $\mfr=\T^R\setminus\Mfr$. For
any $\alpha\in\mfr$ some coordinate satisfies
\begin{equation}\label{eq:smallcoord}
 L_P(\alpha_i)\ll P^{-\lambda}\log P,\qquad\lambda=\theta/(2R).
\end{equation}
Indeed approximate each coordinate by Dirichlet with parameter $\lceil P^{d-\lambda}\rceil$. If all
denominators are at most $P^\lambda$, their product gives a simultaneous approximation on $\Mfr$.
Apply \eqref{eq:LP} to a remaining denominator.

For the first list $f$ let $D_A$ be the degree sum of $A$. With a fixed smooth cutoff $w_1$ and a
linear twist $\ell_1$, set
\[
 U_a(\alpha)=\sum_{\substack{x\in\Z^m\\A(x)=a}}w_1(x/P)e(\alpha\cdot G(x)+\ell_1(x)).
\]
Uniformly in $\ell_1$,
\begin{equation}\label{eq:Usys}
 \int_{\mfr}\sum_a|U_a(\alpha)|^2\dd\alpha\ll P^{2m-Rd-D_A-\lambda/2}.
\end{equation}
Indeed Parseval in $a$ identifies the left side with the integral over $\alpha\in\mfr$ and all
frequencies $\beta$ for $A$ of the squared sum with phase $\alpha\cdot G+\beta\cdot A+\ell_1$. Apply
the proof of Proposition~\ref{prop:second} with $s=1$ to this list. The $r_f$ polars have degree sum
$D_f$ and rank-drop dimension at most $r_f+h-2$ by Lemma~\ref{lem:polar}. Thus \eqref{eq:one} suffices
in Corollary~\ref{cor:shared}. Orthogonality in all frequencies gives $O(P^{2m-D_f+\eps})$ in place of
\eqref{eq:A}. The nonconstant polar values occupy a box of size $O(P^{D_f-Rd-D_A})$. In \eqref{eq:T}
sum first over the first polar of the $G_i$ selected by \eqref{eq:smallcoord} and sum the other
coefficients trivially. This saves $P^\lambda/\log P$, and the powers involving $D_f$ cancel. Fourier
inversion leaves the linear twist unrestricted.

With $A$ empty this gives the minor-arc estimate for Theorem~\ref{th:weakmean}. In the two-block case
define $V_c$ similarly for $g$, with a second cutoff and twist. Corollary~\ref{cor:shared}, with \eqref{eq:equal} for $h'=1$, gives
\[
 \int_{\T^R}\sum_c|V_c(\alpha)|^2\dd\alpha\ll P^{2l-Rd-D_B+\eps}.
\]
Here $D_B$ is the degree sum in $B$. Since $e(\alpha\cdot\Psi(a,c))$ has modulus one, the absolute
value of the product-weight sum is bounded by
\[
 \sum_a|U_a|\sum_c|V_c|\ll P^{(D_A+D_B)/2}
 \left(\sum_a|U_a|^2\sum_c|V_c|^2\right)^{1/2}.
\]
Cauchy--Schwarz in $\alpha$ gives a minor-arc first moment $O(P^{n-Rd-\lambda/4+\eps})$. For a general
weight insert product cutoffs equal to one on its support, then Fourier invert at cost
$O(\|w\|_{C^{n+1}})$. The estimates are uniform in both twists.

\subsection{Absolute convergence for systems}
\begin{lemma}\label{lem:systemmajor}
Suppose $R\ge2$ and $n\ge(4R+3)(d-1)+R$. For $w\in C_c^\infty(\R^n)$ put
\[
 A(q,\mathbf a)=q^{-n}\sum_{x\bmod q}e(\mathbf a\cdot\mathbf F(x)/q),\qquad
 I_w(\gamma)=\int_{\R^n}w(x)e(\gamma\cdot\mathbf F(x))\dd x .
\]
With the star imposing $\gcd(q,a_1,\ldots,a_R)=1$, one has
\[
 \sum_{q\ge1}q^{1/4}\sideset{}{^*}\sum_{\mathbf a\bmod q}|A(q,\mathbf a)|
 +\int_{\R^R}(1+\|\gamma\|_\infty)^{1/4}|I_w(\gamma)|\dd\gamma<\infty .
\]
\end{lemma}
\begin{proof}
Put $G_b=b\cdot\mathbf F$ and $m=n-R+1$. For $b\ne0$ the affine critical cone of $G_b$ has dimension
at most $R-1$. Euler's identity gives $G_b=0$ there, and intersecting with the other $R-1$ forms in a
basis leaves only the origin. This also works in all sufficiently large characteristics.

On each chart $b_i=1$ let $\mathcal I$ be the ideal generated by the $n$ components of $\nabla_xG_b$
in the $N=n+R-1$ variables $(x,b')$, omitting $b_i$. Its log canonical threshold is at least
$m/(d-1)$. Indeed, at $(0,b)$ restrict first to fixed $b$ and then to a general $m$-plane in $x$. The
restricted generators have no common projective zero. Blowing up the origin principalises the ideal
with order $d-1$ and log discrepancy $m$. The restriction inequality gives the bound at $(0,b)$ and
homogeneity and lower semicontinuity extend it everywhere \cite[Theorem~1.1 and
Property~1.17]{Mustata}.

Set $c=4R+2<m/(d-1)$. On compact real boxes and on $\Z_p^N$ with normalised Haar measure, respectively,
\begin{align*}
 \vol\{(x,b'):\|\nabla G_b(x)\|_\infty\le u\}&\ll u^c &&(0<u\le1),\\
 \vol\{(x,b'):\nabla G_b(x)\equiv0\bmod p^t\}&\ll p^{-ct} &&(t\ge1).
\end{align*}
Resolve the single ideal $\mathcal I$ over $\Q$, with orders $M_j$ and log discrepancies $\nu_j$.
Changing variables in the integral of the inverse $c$th power of the maximum norm gives exponents
$\nu_j-1-cM_j>-1$ in normal crossing coordinates. This proves integrability over $\R$ and at each
fixed prime. For uniformity spread out the resolution and its charts away from finitely many primes.
As in \cite[\S3]{Denef}, a stratum on which precisely $s$ divisors meet has $O(p^{N-s})$ residue
points. Above each such point the integral is at most
\[
 p^{-(N-s)}\prod_{j=1}^s\sum_{k\ge1}p^{-k(\nu_j-cM_j)}.
\]
The remaining coordinates are fixed modulo $p$, and after removal of the common monomial the
generators generate the unit ideal. The series are uniformly bounded. Integrating over the indicated
sublevel sets gives the assertions.

For large $p$ and $\mathbf a\not\equiv0\bmod p$, Bertini and the critical locus bound give an
$m$-plane over $\mathbb F_p$ on which $G_{\mathbf a}$ restricts to a non-singular form. The
discriminant of the restriction is a non-zero polynomial of bounded degree in the parametrising matrix
and cannot vanish on the entire grid. Apply \cite[Théorème~8.4]{Deligne} on each coset to obtain
$|A(p,\mathbf a)|\ll p^{-m/2}$.

For $h\ge2$ put $t=\lfloor h/2\rfloor$. Average shifts by $p^{h-t}v$ with $v\bmod p^t$. Only terms
with $\nabla G_{\mathbf a}(x)\equiv0\bmod p^t$ remain. Partition the primitive vectors by a unit
coordinate $a_i$. For fixed $a_i$ the change $b_j=a_j/a_i$ for $j\ne i$ preserves Haar measure, and
division by $a_i$ preserves the gradient congruence. Passing from normalised Haar average in $\mathbf
a$ to the sum over residues costs $p^{hR}$. The joint sublevel bound therefore yields
\[
 \sideset{}{^*}\sum_{\mathbf a\bmod p^h}|A(p^h,\mathbf a)|
 \ll p^{hR-ct}\le p^{-h(R+2)/3}.
\]
Since $m/2>R+5/4$, the weighted prime and prime power bounds are summable. The Chinese remainder
theorem gives the series assertion.

For the integral write $\gamma=Tb$ with $1\le\|b\|_\infty\le2$ and $T\ge1$ dyadic. On $|\nabla
G_b|\le2u$, with $u=T^{-1/3}$ and Euclidean length, the contribution averaged over this annulus in $b$
is $O(u^c)$ in absolute value. Divide by a coordinate of maximum modulus and use the real estimate on
its chart. On the complement of $|\nabla G_b|\le u$ insert a smooth cutoff and integrate by parts $l$
times with $\nabla G_b/|\nabla G_b|^2$. Derivatives of order $j$ of the cutoff and field are
$O_j(u^{-j})$ and $O_j(u^{-1-j})$, respectively. This gives $O_l((Tu^2)^{-l})$. Taking $l=c$ bounds
the weighted dyadic contribution by $O(T^{R+1/4-c/3})$, which is summable.
\end{proof}
\subsection{Completion of the proofs for systems}
Use Poisson summation on $\Mfr$ as in Lemma~\ref{lem:major}, now with dot products. The arcs are
disjoint and each non-zero frequency has the saving $O_N((P^{\theta-1}/|h|)^N)$ in the integral. For
$R\ge2$ Lemma~\ref{lem:systemmajor} extends the main term to the full series and integral with a power
saving by truncating first at $q=P^{\theta/2}$ and then at $\|\gamma\|_\infty=P^{\theta/2}$. For $R=1$
use Lemma~\ref{lem:major}. Thus uniformly in $\mathbf b$,
\[
 E_w(P;\mathbf b)=\int_{\mfr}S_w(\alpha)e(-\alpha\cdot\mathbf b)\dd\alpha+O(P^{n-Rd-\eta_0})
\]
for some $\eta_0>0$. Bessel's inequality, \eqref{eq:Usys} with empty $A$, and summing the squared
error over $O(P^{Rd})$ targets give Theorem~\ref{th:weakmean}. Its exceptional-set estimate follows by
Chebyshev. The first moment obtained for \eqref{eq:interaction} gives Theorem~\ref{th:interaction}.
For $R=1$ the errors depend at most linearly on a fixed smooth norm for bounded support, so
Section~\ref{sec:box} applies.
\subsection{A sharper exceptional set for systems}
\begin{theorem}\label{th:mean}
Assume weak Bombieri--Lang. Let $\mathbf F$ be as at the start of this section, and $w$ a fixed smooth
compactly supported weight. For an integer $s\ge1$ put
\[
 r_s=R\binom{d+s-1}{s},\qquad D_s=R\binom{d+s}{s+1}.
\]
Suppose
\[
 2n-2(r_s+R-2)\ge3D_s-1,\qquad n-R+1\ge(3R+3s+7)(d-1).
\]
For fixed $C>0$ and $\eps>0$ we have
\[
 \sum_{\|\mathbf b\|_\infty\le CP^d}|E_w(P;\mathbf b)|^2
 \ll_{\mathbf F,w,C,s,\eps}P^{2n-Rd-s+\eps}.
\]
For any $\delta>0$ the error exceeds $P^{n-Rd-\delta}$ in absolute value for at most
$O(P^{Rd-s+2\delta+\eps})$ targets in this box. For fixed $s$, $n\ge C_sRd^{s+1}$ suffices. One may
take $C_1=13/4$.
\end{theorem}
For instance, when $s=R=1$ the lower bound on $n$ is
\[
 \max\{(3d^2+7d-6)/4,13(d-1)\}.
\]
The first term
is larger for $d\ge14$.
\begin{proof}
For $s=1$ the first lower bound is at most $2Rd^2$, and the second at most $13R(d-1)\le13Rd^2/4$.
These bounds cover the standing assumptions. For small $\rho>0$ put $X=P^{1-\rho}$ and take as major
arcs the union over reduced vector fractions of $q+P^d\|q\alpha-\mathbf a\|_\infty\le X$. They are
disjoint for large $P$. Off them,
\[
 L(\alpha)=P^{-1}\sum_{|h|\le P}\prod_{i=1}^R
 \min\{1,(P^{d-1}\|h\alpha_i\|)^{-1}\}
 \ll_R P^{-1+(R+1)\rho}(\log P)^R.
\]
Indeed divide the integers $h$ into $O(P^\rho)$ intervals of length at most $X/2$. Within each the
points $h\alpha$ are separated in the torus maximum norm by at least $X/(2P^d)$, since a closer pair
yields a major arc approximation after reduction. Partition the torus into boxes of side comparable
to, and at most, $X/(4P^d)$. Each box contains at most one point per interval. In each coordinate the
sum of the suprema of the factor over the cells is $O(P^\rho\log P)$, proving the bound.

Translate in $s$ directions as in Proposition~\ref{prop:second}, applying Lemma~\ref{lem:polar} to the
full system. In \eqref{eq:A} the bound becomes $O(P^{2n-D_s+\eps/4})$ by Corollary~\ref{cor:shared}.
The nonconstant polar values occupy a box of size $O(P^{D_s-Rd})$. In \eqref{eq:T} sum over all $Rs$
linear coefficients. Each translation coordinate supplies one copy of $L(\alpha)$, so the minor-arc
second moment is
\[
 \ll P^{2n-Rd+\eps/4-s+s(R+1)\rho}(\log P)^{Rs}.
\]
Choose $\rho<\min\{1/8,1/(s+1),\eps/(4s(R+1))\}$.

For the main term use the proof of Lemma~\ref{lem:systemmajor}, valid also for $R=1$ without
parameters. Take $c=3R+3s+6<(n-R+1)/(d-1)$. The primitive-residue sum at $p^h$, $h\ge2$, is $\ll
p^{hR-c\lfloor h/2\rfloor}\le p^{-h(s+2)}$ since $\lfloor h/2\rfloor\ge h/3$, including $h=3$. The
prime estimate permits the weight $q^{s+1}$ since $(n-R+1)/2>R+s+2$. The dyadic integral with weight
$(1+\|\gamma\|_\infty)^{s+1}$ is $O(T^{-1})$. Removing the weights gives tails $O(X^{-(s+1)/2})$
beyond $X^{1/2}$, also with the integral cutoff $X^{1/2}-1$. The non-zero Poisson frequencies are
negligible by Lemma~\ref{lem:major} with sufficiently many derivatives. The error
$O(P^{n-Rd}X^{-(s+1)/2})$ for each target contributes $O(P^{2n-Rd-s})$ after squaring and summing.
Bessel's inequality for the minor arcs proves the result.
\end{proof}
If $\mathcal B$ is any subset of this box of size at least $P^{Rd-s+\tau}$ for $\tau>0$, then
Cauchy--Schwarz with $\eps=\tau/2$ gives
\[
 \frac1{\#\mathcal B}\sum_{\mathbf b\in\mathcal B}|E_w(P;\mathbf b)|
 \ll_{\mathbf F,w,C,s,\tau}P^{n-Rd-\tau/4}.
\]
Theorem~\ref{th:mean} allows zero to be exceptional when $s\le Rd$.
Removing that exception for an arbitrary system, even one form, in polynomially
many variables remains open in this argument.
\subsection{Two blocks and one extra variable}
\begin{corollary}\label{cor:threeblocks}
Assume weak Bombieri--Lang. Let $F=G(x,z)+J(y,z)+K(u,z)$ be a non-singular integral form of degree
$d\ge2$ with integral degree-$d$ summands. Let the blocks $x,y,u,z$ have sizes
$m,l,a,k$, respectively. Suppose $G(x,0)$ and $J(y,0)$ are non-singular and
$K(u,0)$ is non-zero. If $m,l\ge d$ and $a\ge1$, then \eqref{eq:HL} holds uniformly in
$b$ for smooth weights and the sharp box, for every $k\ge0$.
\end{corollary}
\begin{proof}
Fourier inversion reduces the minor-arc estimate to a product box with arbitrary linear twists. For
fixed $z$ denote the three block sums by $U_z,V_z,W_z$. For each $z$, apply \eqref{eq:equal} to $G(\,\cdot\,,z)$ and
$J(\,\cdot\,,z)$. Orthogonality and summation over $z$ give
\[
 \int_\T\sum_z|U_z|^2\dd\alpha\ll P^{2m+k-d+\eps},\qquad
 \int_\T\sum_z|V_z|^2\dd\alpha\ll P^{2l+k-d+\eps}.
\]
The leading forms in $x$ and $y$ are $G(x,0)$ and $J(y,0)$, respectively,
so the implied constants are uniform in $z$.

Choose a primitive integral $v$ with $c=K(v,0)\ne0$. Partition the $u$-box into $O_v(P^{a-1})$ lattice
intervals on lines parallel to $v$. On each the leading coefficient of the phase is $c\alpha$,
independently of the line and $z$. For $\alpha\in\Darc$, Dirichlet gives a reduced fraction
approximating $c\alpha$ with denominator $q\le\lceil P^{d-1/2}\rceil$ and $\|qc\alpha\|\le P^{1/2-d}$.
For large $P$ we must have $q>P^{1/2}$, since otherwise $|c|q$ contradicts the definition of $\Darc$.
On intervals of length $T\ge P^{1-1/(4d)}$ we have $q^{-1}+T^{-1}+qT^{-d}\ll P^{-1/4}$. Weyl's
inequality \cite[Chapter~2]{Vaughan} there, and the trivial bound on shorter intervals, yield $W_z\ll
P^{a-\eta_1}$ for some $\eta_1>0$. Cauchy--Schwarz in $\alpha,z$ gives
\[
 \int_{\Darc}\sum_z|U_zV_zW_z|\dd\alpha\ll P^{n-d-\eta_1+\eps}
\]
uniformly in the twists. Fourier inversion costs $O(\|w\|_{C^{n+1}})$ for bounded support. Apply
Lemma~\ref{lem:major} and Section~\ref{sec:box}.
\end{proof}
For $k=0$ and $K(u)=cu^d$ we recover Theorem~\ref{th:blocks}. In the diagonal case this is the
familiar deduction from a critical moment of a one-dimensional Weyl sum. Here the first two blocks can
be arbitrary non-singular forms in $d$ variables each.
\subsection{One product of two forms}
\begin{corollary}\label{cor:product}
Assume weak Bombieri--Lang. Suppose $F(x,y)=G(x)+J(y)+A(x)B(y)$ is non-singular of degree $d$ in
$n=m+l>2d$ variables. Let $G,J$ have degree $d$ and $A,B$ degrees $a,c\ge1$, with $a+c=d$. Suppose
$(G,A)$ and $(J,B)$ define smooth complete intersections of codimension two in their respective
projective spaces. If $2m\ge3(d+a)$ and $2l\ge3(d+c)$, then \eqref{eq:HL} holds for smooth weights and
the sharp box.
\end{corollary}
\begin{proof}
Use the arcs $\mfr$ of Section~\ref{sec:systemsminor} with $R=1$ and $\theta=1/4$. The matrix
$M_{uv}=e(\alpha uv)$ for $|u|\ll P^a$, $|v|\ll P^c$ satisfies
\[
 \|M\|_{\rm op}^2\ll P^d(q^{-1}+P^{-a}+P^{-c}+qP^{-d})\log(2q)
\]
for $|\alpha-b'/q|\le q^{-2}$ and $(b',q)=1$. Indeed an absolute row sum of $MM^*$ is $\ll\sum_{|h|\ll
P^a}\min(P^c,\|h\alpha\|^{-1})$. Apply the spacing argument of \eqref{eq:LP} and the row sum bound for
Hermitian matrices. Dirichlet approximation as in \eqref{eq:smallcoord} gives $\|M\|_{\rm op}\ll
P^{d/2-\lambda/2}(\log P)^{1/2}$ on $\mfr$.

With product cutoffs the sum is $\sum_{u,v}U_u M_{uv}V_v$. Use the operator norm, Cauchy--Schwarz in
$\alpha$ and Corollary~\ref{cor:shared} on both lists. The integrated squared norms are $\ll
P^{2m-d-a+\eps}$ and $\ll P^{2l-d-c+\eps}$. The factor $P^{d/2}$ cancels and the saving remains.
Complete the proof as for Theorem~\ref{th:interaction}.
\end{proof}
\begin{remark}
For example take Fermat forms $G,J$ and general $A,B$ of the indicated degrees. Bertini gives the two
smooth complete intersections. Scaling the product by a general non-zero scalar preserves
non-singularity since the sum at scalar zero is non-singular. The open conditions allow integral
coefficients.
\end{remark}

\section{Mixed terms and a small group of variables}\label{sec:products}
One group can have just $d+1$ variables, and the groups may share variables. We integrate the estimate
for the sum over the mixed coefficients. A product of degrees $a,d-a$ can then contribute as much as
$\min(a,d-a)$ to the criterion.

Write $x,u,v,z$ for groups of $m,s,l,k$ variables and $n=m+s+l+k$. Consider the integral form
\begin{equation}\label{eq:many}
 F=G(x,z)+J(u,v,z)+\sum_{i=1}^r A_i(x,z)B_i(u,v,z),
\end{equation}
where $G,J$ have degree $d$ and the integral factors have degrees $a_i$, $b_i=d-a_i$, with $1\le
a_i<d$. Put $D_A=\sum_i a_i$. The condition of Corollary~\ref{cor:shared} on a list $f$ of degree sum
$D_f$ in $M$ variables is
\begin{equation}\label{eq:list}2M-\dim V^*(f)-\sigma(f)\ge3D_f-1.\end{equation}
For a smooth complete intersection of codimension $h$ it suffices that $2M\ge3D_f+h-2$.
\begin{theorem}\label{th:many}
Assume weak Bombieri--Lang. Suppose $F$ in \eqref{eq:many} is non-singular, $d\ge2$, $n>2d$, and
$(G(x,0),A_1(x,0),\ldots,A_r(x,0))$ satisfies \eqref{eq:list} in $m$ variables. After numbering the
products, assume that for some $s+t\le r$ the following hold.
\begin{itemize}
\item For $1\le i\le s$, $B_i$ depends only on $u_1,\ldots,u_i,v,z$, has degree $b_i\in\{1,2\}$ and
has non-zero coefficient of $u_i^{b_i}$.
\item For $1\le j\le t$ we have $B_{s+j}=C_j(v,z)$ of degree $c_j\ge2$. If $t>0$, the list
$(C_j(v,0))_{j=1}^t$ satisfies \eqref{eq:list} in $l$ variables.
\end{itemize}
Either selected list may be empty. If
\begin{equation}\label{eq:manydim}s+\sum_{j=1}^t\min(c_j,d-c_j)>d,\end{equation}
then \eqref{eq:HL} holds uniformly in $b$ for smooth weights of fixed compact support and the sharp box.
\end{theorem}
No separate smoothness condition is required for $J$ or the remaining $B_i$. The two conditions on the
selected factors may be imposed in the same fixed invertible rational linear coordinates on $(u,v)$.
\begin{proof}
Fix $0<\rho<1/8$. For $\alpha\in\Darc$ let $H=H(\alpha)=\min_{q\ge1}(q+P^d\|q\alpha\|)$, so that
$P^{1-\rho}<H\le3P^{d/2}$ by Dirichlet approximation. For $1\le b'<d$ put
\[
 K_{b'}(h)=\min\{1,(P^{d-b'}\|\alpha h\|)^{-1}\},\qquad
 \lambda_{b'}(H)=H^{-1}+P^{-\min(b',d-b')}.
\]
For fixed $C$,
\begin{equation}\label{eq:spacing}\sum_{|h|\le CP^{b'}}K_{b'}(h)\ll P^{b'}\lambda_{b'}(H)\log(2P).\end{equation}
Indeed Dirichlet approximation with $Q=\lceil2P^d/H\rceil$ gives a reduced fraction with $q\le Q$,
$|q\alpha-a|\le1/Q$, hence $q\ge H/2$ and $|\alpha-a/q|\le q^{-2}$. The spacing proof of \eqref{eq:LP}
gives \eqref{eq:spacing} with $q^{-1}+P^{-b'}+P^{b'-d}+qP^{-d}$ in place of $\lambda_{b'}(H)$.

First work with a smooth weight. After a rational change of coordinates, clear denominators in the
coordinate map so that the image of the integral lattice has finite index in the new integral lattice.
Transform the weight with the variables and enclose its support in a coordinate box dilated by $P$.
The original box would in general transform to a parallelepiped. Insert the finite character expansion
for the image lattice and Fourier invert the transformed smooth weight. The box sums below therefore
carry arbitrary linear twists, also in the original coordinates.

Write $\ell_x,\ell_y$ for the twists in $x$ and $y=(u,v)$. For each $z$ group $x$ by $A(x,z)=a$, with
$|a'_i|\ll P^{a_i}$ for $a=(a'_1,\ldots,a'_r)$. Set
\begin{align*}
 U_{z,a}&=\sum_{A(x,z)=a}e(\alpha G(x,z)+\ell_x(x)),\\
 T_{z,a}&=\sum_{u,v}e\left(\alpha J(u,v,z)+\alpha\sum_i a'_i B_i(u,v,z)+\ell_y(u,v)\right).
\end{align*}
The $z$ twist has modulus one after exponentiation. Orthogonality and Corollary~\ref{cor:shared} give
\begin{equation}\label{eq:Uz}\int_\T\sum_{z,a}|U_{z,a}|^2\dd\alpha\ll P^{2m+k-d-D_A+\eps}.\end{equation}
For $T_{z,a}$ sum over the full coefficient box. Expanding the square and summing geometrically in the
first $s+t$ coefficients gives
\[
 \sum_a|T_{z,a}|^2\ll P^{D_A}\sum_{u,u',v,v'}\prod_{i=1}^{s+t}K_{b_i}(\Delta B_i),
\]
where $\Delta B_i=B_i(u,v,z)-B_i(u',v',z)$. For fixed $v,v',z$ sum the pairs $u_i,u_i'$ in decreasing
order of $i$. Each step costs at most
\begin{equation}\label{eq:step}O_\eps(P^{2+\eps}(H^{-1}+P^{-1})).\end{equation}
For a linear polynomial each difference has multiplicity $O(P)$, so use \eqref{eq:spacing}. For a quadratic write
\[
 h=A(u_i^2-(u_i')^2)+L u_i-L'u_i'+R,\qquad A\ne0.
\]
Here $A$ is fixed, $L,L'\ll P$ in absolute value, and $|R|\ll P^2$. Then
\[
 (2Au_i+L)^2-(2Au_i'+L')^2=4A(h-R)+L^2-(L')^2.
\]
The divisor bound gives $O_\eps(P^\eps)$ pairs for each non-zero right side and $O(P)$ for the single
exceptional $h$. Since $\min(2,d-2)\ge1$ when a quadratic factor occurs, \eqref{eq:spacing} gives
\eqref{eq:step}.

Let $E_z$ count $v,v'$ with $C(v,z)=C(v',z)$. Cauchy--Schwarz on multiplicities bounds the number for
any prescribed vector difference by $E_z$. Put $D_C=\sum_jc_j$. Corollary~\ref{cor:shared} gives
$\sum_z E_z\ll P^{2l+k-D_C+\eps}$, also trivially for $t=0$. Use \eqref{eq:spacing} for each
difference and absorb logarithms to obtain
\begin{equation}\label{eq:Tz}
 \sum_{z,a}|T_{z,a}|^2\ll P^{D_A+2s+2l+k+\eps}
 (H^{-1}+P^{-1})^s\prod_{j=1}^t\lambda_{c_j}(H).
\end{equation}
After changing coordinates, clear denominators in $J,B_i$ by a common $L_0\ge1$ and use $\alpha/L_0$
for those phases. Since $\|q\alpha\|\le L_0\|q\alpha/L_0\|$, we have $H(\alpha/L_0)\ge H(\alpha)/L_0$.
This changes the spacing estimate only by a constant, and multiplying the $C_j$ by $L_0$ preserves
equalities and ranks.

Summing over $q\le X$ gives $\meas\{\alpha:H(\alpha)\le X\}\ll X^2P^{-d}$. Thus for $H\asymp X$, the
integral of the factors following the power of $P$ in \eqref{eq:Tz} is
\[
 \ll P^{-d}X^2(X^{-1}+P^{-1})^s\prod_{j=1}^t(X^{-1}+P^{-\min(c_j,d-c_j)}).
\]
For $X=P^\theta$ the expression after $P^{-d}$ has order $P^{f(\theta)}$ with
\[
 f(\theta)=2\theta-s\min(\theta,1)-\sum_{j=1}^t\min(\theta,c_j,d-c_j).
\]
This is convex. Its endpoint values on $[1-\rho,d/2]$ are $(2-s-t)(1-\rho)$ and
$d-s-\sum_j\min(c_j,d-c_j)$. Both are negative by \eqref{eq:manydim}, which implies $s+t>2$ since each
summand contributes at most $d/2$. Summing dyadic ranges saves $P^{d+\delta}$ in the integral of
\eqref{eq:Tz} for some $\delta>0$.

Combining \eqref{eq:Uz} with the integral of \eqref{eq:Tz} by Cauchy--Schwarz in $\alpha,z,a$ bounds
the minor-arc first moment by $O(P^{n-d-\delta/2+\eps})$. This estimate is uniform in the twists. For
fixed support and coordinate change, Fourier inversion costs $O(\|w\|_{C^{n+1}})$. Take $\eps$ small
and use Lemma~\ref{lem:major} for the smooth formula in the original coordinates.
Section~\ref{sec:box}, applied there, gives the original sharp box.
\end{proof}
For example take $s=r=d+1$, $l=k=t=0$, and $B_i=u_i$ or $u_i^2$ (the latter for $d\ge3$). If $(G,A)$
defines a smooth complete intersection it suffices that
$2m\ge3(d+\sum_i a_i)+d$. The right side is at most $3d^2+4d-3$. Unselected products may have
arbitrary positive complementary degrees. For smooth $(G,A)$ the required lower bound on $m$ is
$O(d(r+1))$.

Alternatively take $s=k=0$, $r=t=3$ and $c_j=\lfloor d/2\rfloor$ for $d\ge4$. Then $3\lfloor
d/2\rfloor>d$. If $(G,A)$ and $C$ define smooth complete intersections the conditions become
\[
 2m\ge3(d+3\lceil d/2\rceil)+2,\qquad 2l\ge9\lfloor d/2\rfloor+1.
\]
Both examples require the entire form to be non-singular. Start with non-singular $G,J$ and choose the
other forms generally subject to the indicated conditions. Bertini gives the smooth complete
intersections and, since $G+J$ is non-singular, scaling all products by a common integer outside a
finite set preserves non-singularity.

\section{The major arcs for a singular form}\label{sec:sing}
We prove the major-arc formula used in Theorem~\ref{th:asym}. Put
$\sigma=\dim_\C\{x:\nabla F(x)=0\}$ and $M=n-\sigma$.
Since $s\ge1$, the parameters of that theorem satisfy $r\ge d$ and
$D\ge d(d+1)/2$. Consequently \eqref{eq:rankcond} implies
\begin{equation}\label{eq:Mexcess}
 M\ge\frac{3d^2+7d-6}{4}
   =4(d-1)+1+\frac{3(d-1)(d-2)}4 .
\end{equation}
In particular $M>2d$ for $d\ge2$. The following estimate suffices for the major arcs.

\begin{proposition}\label{prop:singmajor}
Let $F$ be an integral form of degree $d\ge2$ with $M\ge4(d-1)+1$.
For smooth weights on a fixed compact box the series and integral of
Section~\ref{sec:major} converge absolutely, with power savings in their
tails uniform in the target. The major-arc formula of Lemma~\ref{lem:major}
holds.
\end{proposition}
\begin{proof}
Restrict the gradient ideal at zero to a general $M$-plane. The restriction
has its only common zero at the origin, so its log canonical threshold is
$M/(d-1)$. The restriction inequality, homogeneity and the change of
variables in Lemma~\ref{lem:systemmajor} give the real and $p$-adic
sublevel estimates there for every $c<M/(d-1)$, with no pencil parameters.

Take $c=4+1/(2(d-1))$ and $\delta=1/(12(d-1))$. By Bertini one may choose a rational $M$-plane on which $F$ restricts to
a non-singular form. Its reduction has the same property for all sufficiently large
$p$. Deligne's estimate on each coset of this plane gives $|A(p,a)|\ll_F p^{-M/2}$ for $p\nmid a$. The
weighted sum at primes thus converges since $M/2>2+\delta$.
For $h\ge2$, averaging shifts as in Lemma~\ref{lem:systemmajor} gives
\[
 p^{\delta h}\sum_{a\bmod p^h}^{*}|A(p^h,a)|
 \ll_F p^{(1+\delta)h-c\lfloor h/2\rfloor}.
\]
In each parity class the right side decreases geometrically, with ratio
$p^{2+2\delta-c}$. The first exponents, at $h=2$ and $h=3$, are
$2+2\delta-c$ and $3+3\delta-c$. The larger is
$-1-1/(4(d-1))$. Thus the sum over prime powers $h\ge2$ converges,
including the finitely many bad primes. Multiplicativity gives absolute
convergence with weight $q^\delta$.

For $T=|\gamma|\ge1$, split the oscillatory integral at
$|\nabla F|\asymp T^{-1/3}$ as in Lemma~\ref{lem:systemmajor}.
The small-gradient region contributes $O_{F,w}(T^{-c/3})$ and integration
by parts on the complement gives the same bound. Since $c/3>1+\delta$,
the integral converges with weight $(1+|\gamma|)^\delta$. All weight
dependence is controlled by a fixed smooth norm. These two weighted
estimates give the power tails, and Poisson summation on the major arcs
is exactly as in Lemma~\ref{lem:major}.
\end{proof}

\section{A limitation of exact linear representations of translates}\label{sec:sparse}
A sparse set of shifts might reduce the number of polars. The following obstruction applies even to
integral shifts chosen separately for every $P$ and $F$.
\begin{proposition}\label{prop:sparse}
Put $k=\lfloor d/2\rfloor$ for $d\ge2$. There is a nonempty Zariski open subset, defined over $\Q$, of
the space of non-singular degree-$d$ forms in $n$ variables with the following property. Fix
$C,\delta>0$ and $1\le m\le n$. Let $A\subseteq[-CP,CP]^n\cap\Z^n$ have at least $P^{m-1+\delta}$
elements. If for each $h\in A$ one has an identity
\[
 F(x+h)-F(x)=c(h)+\sum_{i=1}^L a_i(h)G_i(x)
\]
of polynomials in $x$, then $L\ge\binom{m+k-1}{k}$ for all sufficiently large $P$ in terms of $n,d,C,\delta$.
\end{proposition}
\begin{proof}
For $E=\C^n$ consider the linear map $\operatorname{Sym}^kE\to\operatorname{Sym}^{d-k}E^*$ given by
$h^{\otimes k}\mapsto[t^k]F(x+th)$. Injectivity is a nonempty open condition. Take $F$ to be the sum
of the $d$th powers of $N=\dim\operatorname{Sym}^kE$ general linear forms $\ell_i$. Both the
$\ell_i^k$ and the $\ell_i^{d-k}$ are independent since pure powers span each space and $d-k\ge k$.
The image is $\binom dk\sum_i\ell_i(h)^k\ell_i^{d-k}$, giving rank $N$. Intersect with the non-singular
locus. Integral forms occur by Zariski density.

Order monomials in $h$ by graded lexicographic order, retaining each whose evaluations on $A$ are
independent of earlier evaluations. Interpolation gives exactly $|A|$ retained monomials. They are
closed under divisibility, since multiplication by a monomial preserves the order in a dependence.
Every exponent is at most $2\lfloor CP\rfloor$, by the univariate vanishing polynomial in each
coordinate. Only $O_{n,d,C}(P^{m-1})$ monomials in this range have fewer than $m$ exponents at least
$k$. Some retained monomial is therefore divisible by the $k$th power of a product of $m$ distinct
variables. All degree-$k$ monomials in those variables were retained. The span of $h^{\otimes k}$ for
$h\in A$ has dimension at least $\binom{m+k-1}{k}$. Injectivity gives the same bound for the span of
the degree-$(d-k)$ parts in $x$ of the translates.
\end{proof}
Give the shifts weights $\mu_h$ of sum one, combining repeated shifts. The diagonal in the squared
average of unit phases contributes $\sum_h|\mu_h|^2\ge|A|^{-1}$. A bound that retains this diagonal
and estimates the off-diagonal absolutely can save $P^{-u}$ only if $|A|\gg P^u$. This applies also to
independent averages combined over total shifts. With Cauchy--Schwarz alone, a second moment of size
$P^{2n-d-u+\eps}$ needs $u>d$ for a first-moment power saving. Taking $m=d+1$ gives by Stirling
\[
 L\gg d^{-1/2}(3\sqrt3/2)^d.
\]
If one retains $2(d-j-2)<u$ with $j=O(\log d)$ from dilated differencing, take $m=2(d-j-2)+1$ to
obtain $L\ge(25\sqrt5/16)^{d-o(d)}$. These bounds concern exact linear representations and estimates
paying for the diagonal in full. Nonlinear representations, cancellation with the off-diagonal and
separate estimates for groups of shifts remain possible.

\appendix
\section{Uniform estimates on fibres}\label{app:fibres}
All degrees of affine varieties are those of their projective closures. General type for an integral
variety refers to a smooth projective model. A bounded family is one described by finitely many
constructible conditions in a fixed space of finite type. Integral subvarieties of bounded degree in
fixed ambient dimension vary in bounded families, by stratifying Chow varieties or using the integral
loci of the finitely many relevant Hilbert schemes. We work in characteristic zero with geometric
components.
\begin{lemma}
\label{lem:mark}
Assume weak Bombieri--Lang over $\Q$. In a bounded family of affine algebraic sets $Z\subset\A^l$, one
can mark a constructible subset $E_Z\subset Z$, uniformly in the parameters, as follows. If every
positive-dimensional component of $Z$ is of general type then $E_Z$ is non-dense in each such
component. If also $Z$ is defined over $\Q$ then $\#(Z(\Q)\setminus E_Z)$ is bounded in terms of the
family alone.
\end{lemma}
\begin{proof}
Use \cite[Lemmas~2.2 and~2.3]{DW}. The first gives under our hypothesis a hypersurface containing all
rational points of a positive-dimensional geometrically integral projective variety of general type
over $\Q$, without containing the variety itself. Its degree is bounded in terms of the ambient
dimension and the degree of the variety. The second is geometric: on an integral projective variety of
general type the union of positive-dimensional integral subvarieties of bounded degree which are not
of general type lies in a proper closed subset. This union is constructible in projective families.

Adapt \cite[Proposition~2.1]{DW} to reducible affine fibres. Take projective closures of the
components. For a positive-dimensional member $T$ of general type defined over $\Q$, replace it by the
components of its intersection with the hypersurface above. For such a $T$ not defined over $\Q$,
intersect it with a distinct Galois conjugate. Either operation covers its rational points. Stop on
points and on members that are not of general type. Dimension drops at every step, so Bézout bounds
both the number and the degrees of all terminal members by some $D_0$ depending only on the family.

Mark the affine points lying on any positive-dimensional integral subvariety of the projective closure
of $Z$ of degree at most $D_0$ which is not of general type. This prescription applies to geometric
parameters, and the second input gives constructibility after stratifying to take closures. On a
component of general type, intersection with the other components is already non-dense, and the second
input applies to the component itself. Only terminal points are needed outside the marked locus.
\end{proof}
For a projective family the locus of geometrically integral fibres of general type is constructible.
Stratify for flatness and geometric integrality and use Nakayama's theorem as in
\cite[Theorem~1.2]{vBJK}. The condition that all positive-dimensional components are of general type
is also constructible. Parametrise integral subvarieties of degree bounded by the total degree of the
fibre and select the maximal ones by the constructible incidence of strict inclusion. For affine
families take closures, retaining components meeting the affine chart. Equivalently, on each
irreducible parameter stratum take the closure of the generic fibre and shrink so formation of the
closure commutes with passage to fibres. Noetherian induction treats the remaining parameters.

Two consequences will be useful. In a bounded constructible family, a specialised constructible subset
non-dense in an integral affine $V$ lies on a polynomial of bounded degree non-zero on $V$. On finitely
many affine parameter charts express the subset as a finite union of pieces given by equations and
inequations. On each nonempty piece an equation is non-zero on $V$, since otherwise the piece contains
a nonempty open of $V$. Take the product of one such equation per nonempty piece. Secondly, in affine
space a point outside this zero set may be chosen with uniformly bounded integral coordinates: a
non-zero polynomial of degree $B$ cannot vanish on the grid $\{0,\ldots,B\}^l$.
\begin{lemma}[Uniform slicing]\label{lem:slice}
Assume weak Bombieri--Lang. Let $V\subset\A^N$ be geometrically integral over $\Q$, of degree at most
$D$. Suppose $1\le c<\dim V$ and that a general section of the projective closure by $c$ hyperplanes
is of general type. There is a polynomial $Q$ of degree $O_{N,D,c}(1)$, non-zero on $V$, such that for
every $P\ge1$
\[
 \#\{x\in V(\Q)\cap\Z^N:\|x\|_\infty\le P,\ Q(x)\ne0\}\ll_{N,D,c}P^c .
\]
\end{lemma}
\begin{proof}
For a $c\times N$ matrix $M$ and column $b$, consider $Z_{M,b}=V\cap\{Mx=b\}$. Call $(M,b)$ good if
the projective section $Mx=bx_0$ is integral of dimension $\dim V-c$, is of general type, and meets
$x_0\ne0$. These are constructible conditions. A general pair is good by Bertini and the hypothesis.
For general $M$, $x\mapsto Mx$ on $V$ is dominant and general $b$ gives a good pair.

For each $M$ exclude the points $x$ with $(M,Mx)$ not good, and on good fibres exclude the marked
locus of Lemma~\ref{lem:mark}. The excluded set is constructible uniformly in $V,M$. For general $M$
it has dimension less than $\dim V$ by dominance and the dimension bound on good fibres. The matrices
for which this fails form a non-dense constructible set uniformly in $V$, by constructibility of fibre
dimension. The grid argument gives a permissible integral $M$ of bounded entries. The polynomial
observation applied to the excluded subset of $V$ gives $Q$. There are $O_{N,D,c}(P^c)$ possible
integral $b$ and boundedly many remaining rational points on each fibre.
\end{proof}
\begin{lemma}\label{lem:productpoly}
Let $Y$ be an integral variety over an algebraically closed field, $S\subset Y$ a finite set and
$k\ge1$. Let $G$ be a polynomial of degree at most $B$ non-zero on $Y^k$, multihomogeneous in the
projective case. If $M_B(S)$ is the maximum number of points of $S$ in a proper hypersurface section
of $Y$ cut out in degree at most $B$, then
\[
 \#\{y\in S^k:G(y)=0\}\le k|S|^{k-1}M_B(S).
\]
\end{lemma}
\begin{proof}
The assertion for $k=1$ is immediate. Choose $z\in Y$ for which $G(\,\cdot\,,z)$ is non-zero on
$Y^{k-1}$. Tuples of first $k-1$ entries for which $G$ vanishes identically in its final entry lie on
this specialised hypersurface. Apply induction to them and allow all last entries. For each remaining
tuple there are at most $M_B(S)$ possible last entries.
\end{proof}

\section{Counting on products of affine cones}\label{app:cones}
For $Y\subset\PP^{n-1}$ let $C(Y)\subset\A^n$ be its affine cone, with $C(Y)^k$ in its ordinary
embedding in $\A^{kn}$. The number of hyperplanes needed for a section of general type exceeds $ka$ by
at most two, independently of $k$.
\begin{lemma}\label{lem:join}
Work over $\overline\Q$. Let $Y$ be integral of dimension $m\ge1$, and let $H$ be the pullback of its
hyperplane class to a smooth projective resolution $\widetilde Y$. Suppose $K_{\widetilde Y}+aH$ is
pseudo-effective for some real $a\ge1$. If $k\ge1$ is integral and $c=\lfloor ka\rfloor+2<k(m+1)$,
then a general section of the projective closure of $C(Y)^k$ by $c$ hyperplanes is of general type.
\end{lemma}
\begin{proof}
The projectivisation $J\subset\PP^{kn-1}$ of $C(Y)^k$ is the join of $k$ copies of $Y$ in disjoint
coordinate spaces. The closure in $\PP^{kn}$ is the projective cone over $J$. A general hyperplane
misses its vertex and cuts out a copy of $J$, on which the remaining $c-1$ hyperplanes induce general
hyperplanes.

On $\widetilde Y^k$ let $H_i,K_i$ be the pullbacks of $H,K_{\widetilde Y}$ from the $i$th factor.
Consider the bundle of lines
\[
 W=\PP_{\widetilde Y^k}\left(\bigoplus_{i=1}^k\cO(-H_i)\right),\qquad L=\cO_W(1),
\]
where $L$ is dual to the tautological line bundle. Retain $H_i,K_i$ after pullback. The inclusion of
the direct sum in the trivial bundle of rank $kn$ gives $W\to J$ pulling back the hyperplane class to
$L$. A general point of $J$ determines the base points by projectivising its non-zero blocks and
lifting to $\widetilde Y$. It then specifies a line in the direct sum. Thus the morphism is birational
and $L$ is big and base point free.

Projecting the tautological line to the $i$th summand gives a non-zero section of $L-H_i$. The
projective bundle formula gives $K_W=\sum_i(K_i+H_i)-kL$, whence
\begin{equation}\label{eq:join}
 K_W+kaL=\sum_{i=1}^k(K_i+aH_i)+(a-1)\sum_{i=1}^k(L-H_i).
\end{equation}
The first sum is pseudo-effective and the second term effective as a real divisor class. As $c-1>ka$,
the integral divisor $K_W+(c-1)L$ is big.

Let $T$ be the intersection of $c-1$ general pullback hyperplanes on $W$. Its dimension is
$k(m+1)-c>0$. Bertini gives smoothness of $T$ and integrality of the corresponding section of $J$. The
complement of the isomorphism locus in $W$ meets the general cuts in dimension strictly less than
$\dim T$. Hence $T$ is integral and birational to that section. A positive multiple of $K_W+(c-1)L$ is
linearly equivalent to a sum of ample and effective divisors. General $T$ is not contained in the
support of the effective divisor. Restriction and adjunction make $K_T$ big.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:count}]
Choose $k\ge3$ depending only on $\eps$ with $2/k\le\eps$ and put $b=a+2/k$. For integral $Y\subseteq
X_{\overline\Q}$ of dimension $m$ and degree at most $D$, let $S=\{x\in U(\Q):x\in Y,\ \htp(x)\le
P\}$. We prove $|S|\ll_{n,D,k}P^b$ by induction on $m$, for every degree bound $D$ in each dimension.
We may suppose $S$ nonempty, so $Y$ meets $U$.

If $m+1\le b$, count integral points of norm at most $P$ on $C(Y)$ to obtain $O_{n,D}(P^{m+1})$.
Indeed an affine variety of dimension $r$ and bounded degree has $O(P^r)$ such points, by slicing each
positive-dimensional component with a nonconstant coordinate and applying Bézout and induction. This
covers $m=0$. If $Y$ is not defined over $\Q$, then $S$ lies on its intersection with a distinct
Galois conjugate, of smaller dimension and total degree at most $D^2$. Apply induction.

Suppose now $Y$ is defined over $\Q$ and $m+1>b$. Then $c=\lfloor ka\rfloor+2<k(m+1)$. The
geometrically integral $V=C(Y)^k$ has dimension $k(m+1)$ and degree at most $D^k$ by Bézout in
disjoint blocks. Lemma~\ref{lem:join} verifies the hypothesis of Lemma~\ref{lem:slice}. We obtain $Q$
of degree at most $B\ll_{n,D,k}1$, non-zero on $V$, for which
\[
 \#\{v\in V(\Q)\cap\Z^{kn}:\|v\|_\infty\le T,\ Q(v)\ne0\}\ll_{n,D,k}T^c\quad(T\ge1).
\]
The constants are uniform in $c<kn$.

Choose a multihomogeneous component $G$ of $Q$ in the $k$ blocks non-zero on $V$. Its vanishing is well
defined on $Y^k$. For a tuple in $S^k$ with $G\ne0$, take primitive representatives $v_1,\ldots,v_k$.
Then $Q(\lambda_1v_1,\ldots,\lambda_kv_k)$ has non-zero coefficient $G(v_1,\ldots,v_k)$ and so is
non-zero at some point of $\{1,\ldots,B+1\}^k$. The resulting integral tuple determines the projective
tuple. Taking $T=(B+1)P$ gives $O_{n,D,k}(P^c)$ tuples with $G\ne0$.

Every proper hypersurface section of $Y$ of degree at most $B$ in the ambient coordinates has
smaller-dimensional components of total degree at most $DB$. By induction it contains $O_{n,D,k}(P^b)$
points of $S$. Lemma~\ref{lem:productpoly} for $G=0$ now yields
\[
 |S|^k\ll_{n,D,k}P^c+|S|^{k-1}P^b.
\]
Since $c\le kb$ this closes the induction. Take $Y=X_{\overline\Q}$ for the projective estimate. Each
non-zero integral vector is a positive multiple of a primitive representative. Allowing both signs
gives at most
\[
 2\sum_{1\le h\le P} N_U(P/h)\ll_{n,\deg X,k}P^b\sum_{h\ge1}h^{-1-2/k}
 \ll_{n,\deg X,\eps}P^{a+\eps}
\]
lifts, as required.
\end{proof}

\end{document}